\documentclass[a4paper,11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,xcolor,float}
\usepackage[margin=1in]{geometry}
\usepackage{url}
\usepackage{microtype}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=green!35!black,urlcolor=blue!50!black]{hyperref}

\theoremstyle{plain}
\newtheorem{maintheorem}{Theorem}

\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}
\newtheorem{theorem}[lemma]{Theorem}
\newtheorem{corollary}[lemma]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[lemma]{Remark}
\numberwithin{equation}{section}

\allowdisplaybreaks[2]

\newcommand{\E}{\mathbb{E}}
\newcommand{\PP}{\mathbb{P}}
\newcommand{\U}{\mathbb{U}}
\newcommand{\Qlaw}{\mathbb{Q}}
\newcommand{\e}{\mathrm{e}}
\newcommand{\dif}{\mathrm{d}}
\newcommand{\eps}{\varepsilon}
\newcommand{\ind}{\mathbf{1}}
\newcommand{\Ent}{\mathsf{H}}
\newcommand{\Fac}{\mathcal{F}}          
\newcommand{\past}{\mathcal{G}}         
\newcommand{\Reg}{\mathrm{Reg}}
\newcommand{\A}{\mathsf{A}}             
\newcommand{\opp}{\iota}                
\newcommand{\cz}{\zeta}                 
\newcommand{\codeg}{\mathrm{c}}
\newcommand{\dett}{\mathrm{const}}      
\newcommand{\cut}{\vartheta}            
\DeclareMathOperator{\ex}{ex}
\DeclareMathOperator{\aut}{aut}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\Var}{Var}
\DeclareMathOperator{\Cov}{Cov}
\DeclareMathOperator{\Poi}{Poi}
\DeclareMathOperator{\KL}{KL}

\newcommand{\leanstatus}{The comparison of a uniformly random one-factorization with the sequential random construction, on which all the proofs rest, has been formally verified in Lean~4 with the library Mathlib, without any hypothesis: in total variation for the first $\kappa N$ rounds, for every fixed $\kappa<1$, and in relative entropy. The code is in the folder \texttt{random-schedules/lean} of the repository \url{https://github.com/emmavine/asymptotic-combinatorics}. The theorems of this paper have not been formally verified.}

\pdftrailerid{}
\hypersetup{pdftitle={Limit theorems for uniformly random one-factorizations of the complete graph},pdfauthor={Emma Vine},pdfdisplaydoctitle=true}

\begin{document}

\title[Random one-factorizations]{Limit theorems for uniformly random\\ one-factorizations of the complete graph}
\author{Emma Vine}
\email{emma.vine000@gmail.com}

\begin{abstract}
A one-factorization of the complete graph $K_N$ is a partition of its edges into $N-1$ perfect matchings, or a schedule of a round-robin tournament. We study a uniformly random one-factorization as $N\to\infty$. The number of two-coloured cycles of length four has mean $N(N-1)/8+o(N)$ and, centred at $N(N-1)/8$ and divided by $N$, converges in law to a centred Gaussian variable of variance $1/8$. With probability tending to one there is no proper sub-one-factorization of any order other than $2$ and $4$, and there are $(1+o(1))N/24$ of order $4$. For fixed $r\ge4$, with probability tending to one the union of any $r$ rounds is an expander, for all choices of the rounds at the same time; this fails for $r=3$, and for no $r\ge3$ are all these unions nearly Ramanujan graphs. This answers a question of Dotan and Linial on typical one-factorizations; the existence of one-factorizations with stronger expansion remains open. Two given rounds are close in total variation to two uniformly random disjoint perfect matchings. We also describe the numbers of copies of fixed coloured patterns, in most cases, and the largest number of four-cycles in the union of two rounds. The proofs look only at a small proportion of the rounds: since the rounds are exchangeable, this determines these statistics for the whole schedule. \leanstatus
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

\subsection{The object}
Let $N=2n$ be even and $d=N-1$. A \emph{one-factorization} of the complete graph $K_N$ is a list $\Fac=(M_1,\dots,M_d)$ of perfect matchings such that every edge of $K_N$ lies in exactly one of them. In the language of tournaments, $N$ teams meet once each in $d$ rounds. We call $M_i$ the $i$-th \emph{round} and $i$ its \emph{colour}. Let $\U$ be the uniform law on one-factorizations. What does a typical one look like?

Dotan and Linial wrote in 2017 that ``we know essentially nothing about the typical properties of one-factorizations for large $n$'' \cite[abstract]{DL}. Some properties have been established since. Gould, Kelly, K\"uhn and Osthus \cite{GKKO} proved that almost every one-factorization of $K_N$ has a rainbow Hamilton path and a rainbow cycle using all the colours; their method applies to properties which fail with probability at most $\exp(-\Omega(N^2))$ in a model that is easier to analyse. Traverso Gianini \cite{TG} announces a large deviation principle for the proportions of edges of each type when the vertices and the colours are divided into classes; this concerns macroscopic proportions, not local patterns such as four-cycles. We are interested here in finer questions: the law of the fluctuations of a statistic, or the existence of a rare substructure.

\subsection{Results}
The union of two rounds is a disjoint union of cycles of even length at least $4$, on which the two colours alternate. For $i\ne k$ let $X_{ik}$ be the number of cycles of length four in $M_i\cup M_k$, and
\[
 X=X(\Fac)=\sum_{1\le i<k\le d}X_{ik}.
\]
These two-coloured four-cycles are the smallest places where a one-factorization can be modified: exchanging the two colours on one of them gives another one-factorization. They are the analogue of the intercalates ($2\times2$ subsquares) of a Latin square.

\begin{maintheorem}\label{thm:clt}
Let $\Fac$ be a uniformly random one-factorization of $K_N$. As $N\to\infty$ through even integers,
\[
 \E X=\frac{N(N-1)}8+o(N)\qquad\text{and}\qquad \frac{X-N(N-1)/8}{N}\Longrightarrow\mathcal N\bigl(0,\tfrac18\bigr),
\]
where $\Longrightarrow$ denotes convergence in law.
\end{maintheorem}

So the mean is known up to an error which is small compared with the standard deviation $N/\sqrt8$ of the limit law. We do not prove that $\Var X\sim N^2/8$; convergence in law gives only $\liminf N^{-2}\Var X\ge\frac18$, by Fatou's lemma (see Section~\ref{sec:remarks}).

A \emph{sub-one-factorization} of order $m\ge2$ is a set $W$ of $m$ vertices such that the edges inside $W$ carry only $m-1$ colours; these colours then form a one-factorization of the complete graph on $W$. Every edge is one of order $2$. It is \emph{proper} if $m<N$.

\begin{maintheorem}\label{thm:sub}
With probability $1-o(1)$, a uniformly random one-factorization of $K_N$ has no proper sub-one-factorization of any order $m\notin\{2,4\}$, and the number of those of order $4$ is $(1+o(1))N/24$.
\end{maintheorem}

The order $m$ may depend on $N$ in any way.

Next we consider the unions of a fixed number $r$ of rounds. For a set $D$ of $r$ colours let $G_D=\bigcup_{i\in D}M_i$, an $r$-regular graph, and let $r=\lambda_1(G_D)\ge\lambda_2(G_D)\ge\dots\ge\lambda_N(G_D)$ be its eigenvalues, with multiplicity.

\begin{maintheorem}\label{thm:unions}
Let $r\ge3$ be fixed.
\begin{enumerate}
\item[(a)] If $r\ge4$, there is $\eps_r>0$ such that with probability $1-o(1)$
\[
 \lambda_2(G_D)\le r-\eps_r\quad\text{and}\quad\lambda_N(G_D)\ge-r+\eps_r\qquad\text{for all sets $D$ of $r$ colours}.
\]
\item[(b)] For every $r\ge3$ there is $\eta_r>0$ such that with probability $1-o(1)$ there is a set $D$ of $r$ colours for which $G_D$ is connected and $\lambda_2(G_D)\ge2\sqrt{r-1}+\eta_r$.
\item[(c)] If $r=3$, the conclusion of \textup{(a)} fails with probability $1-o(1)$. For some $\eps_3>0$, with probability $1-o(1)$ the sets $D$ which violate it are those for which $G_D$ is not connected, and their number is $(1+o(1))N/24$.
\end{enumerate}
\end{maintheorem}

This answers the last question, on almost all one-factorizations, of a series of questions of Dotan and Linial \cite[Section~4.4.1, p.~9]{DL}. They ask whether for every $r\ge3$ and every large even $N$ there is a one-factorization of $K_N$ such that the union of \emph{any} $r$ rounds is a Ramanujan graph (Problem~6), or at least has all its nontrivial eigenvalues between $-2\sqrt{r-1}-\eps$ and $2\sqrt{r-1}+\eps$, for a given $\eps>0$ (Problem~7). They add that much weaker statements would be of great interest, for example with the interval $[-r+\eps,r-\eps]$, and they wonder whether the phenomena of the two problems ``hold for asymptotically almost all one-factorizations''. By (b) they do not, for any $r\ge3$, if in Problem~7 the number $\eps$ is smaller than $\eta_r$. The weaker statement, with some $\eps=\eps_r>0$, holds for almost all one-factorizations if and only if $r\ge4$; in particular, for $r\ge4$ and $N\ge N_0(r)$ even there is a one-factorization with this property. (It cannot hold for every $\eps>0$, since $\max(\lambda_2,-\lambda_N)\ge2\sqrt{r-1}-o(1)$ for all $r$-regular graphs \cite[Theorem~2.7]{HLW}.) As far as we know, Problem~6 and, for small $\eps$, Problem~7, which concern existence, remain open, and so does the existence in the weaker statement for $r=3$.

\begin{maintheorem}\label{thm:two}
Let $i\ne k$ be fixed colours.
\begin{enumerate}
\item[(a)] The total variation distance between the law of $(M_i,M_k)$ under $\U$ and the law of two independent uniform perfect matchings conditioned to be disjoint tends to zero.
\item[(b)] For every fixed $L$ the numbers of cycles of lengths $4,6,\dots,2L$ in $M_i\cup M_k$ converge jointly to independent Poisson variables of means $\frac14,\frac16,\dots,\frac1{2L}$.
\item[(c)] The number of cycles of $M_i\cup M_k$ is $(\frac12+o(1))\log N$ with probability $1-o(1)$.
\end{enumerate}
\end{maintheorem}

For the next statement, a \emph{pattern} $P$ is a finite simple graph without isolated vertices, whose edges are properly coloured by a finite set of colours, all of them used. A \emph{copy} of $P$ in $\Fac$ is the image of $P$ by a pair of injections, of its vertices into $[N]$ and of its colours into $[d]$, such that every edge receives the right colour. For a nonempty set $E'$ of edges of $P$, incident with $v'$ vertices and carrying $c'$ colours, the \emph{excess} is
\[
 \ex(E')=v'+c'-|E'| .
\]
Let $\ex(P)$ be the excess of the set of all edges, $\aut(P)$ the number of automorphisms of $P$ (pairs of permutations of the vertices and of the colours), and $X_P$ the number of copies of $P$ in $\Fac$.

\begin{maintheorem}\label{thm:patterns}
Let $P$ be a fixed pattern.
\begin{enumerate}
\item[(a)] If $\ex(E')<0$ for some $E'$, then $X_P=0$ with probability $1-o(1)$.
\item[(b)] If $\ex(E')>0$ for all $E'$, then $X_P\big/\bigl(N^{\ex(P)}/\aut(P)\bigr)\to1$ in probability.
\item[(c)] If $\ex(P)=0$ and $\ex(E')>0$ for every other $E'$, then $X_P$ converges in law to a Poisson variable of mean $1/\aut(P)$.
\end{enumerate}
\end{maintheorem}

The case where no excess is negative, but some proper subset $E'$ has excess $0$, is not covered.

For example, a two-coloured cycle of length $2l$ has excess $2$ and $4l$ automorphisms: there are $(1+o(1))N^2/(4l)$ of them, with high probability. The complete bipartite graph $K_{3,3}$, coloured by three colours like a Latin square of order $3$, has excess $0$ and $36$ automorphisms, and the number of its copies is asymptotically $\Poi(1/36)$.

Dotan and Linial \cite[Section~4.4.2]{DL} define the \emph{deficit} of a set $S$ of vertices as $\binom{|S|}2$ minus the number of colours of the edges inside $S$. Theorem~\ref{thm:patterns} determines the largest deficit of a set of fixed size, up to one unit.

\begin{maintheorem}\label{thm:deficit}
Let $k\ge4$ be fixed. With probability $1-o(1)$ the largest deficit of a set of $k$ vertices in $\Fac$ is $k-1$ or $k$.
\end{maintheorem}

For $k=4$ it is $3$, because a proper colouring of $K_4$ has at least three colours. In every one-factorization of $K_N$, for $4\le k\le N$, some set of $k$ vertices has deficit at least $k-3$ \cite[Theorem~4]{DL}. Problem~8 of \cite{DL} asks for which $N$, $k$ and $a$ every one-factorization of $K_N$ has a set of $k$ vertices of deficit at least $a$. So for fixed $k$ and large $N$ this is true for $a\le k-3$ and false for $a\ge k+1$. For $k=4$ it is false for $a\ge2$ as well: a set of four vertices has deficit at least $2$ if and only if it carries a two-coloured four-cycle, and Meszka \cite{Mes} constructed one-factorizations without such cycles for all even $N\ge6$. For $k\ge5$ we do not know the answer for $k-2\le a\le k$.

The last result concerns extreme pairs of rounds.

\begin{maintheorem}\label{thm:max}
Let $\mu_r=\binom d2\PP(\Poi(\frac14)\ge r)$ and let $\rho_N$ be the least $r$ such that $\mu_r\le\sqrt{\log N}$. With probability $1-o(1)$,
\[
 \max_{i<k}X_{ik}\in\{\rho_N-1,\rho_N\},\qquad\text{and}\qquad \rho_N\sim\frac{2\log N}{\log\log N}.
\]
\end{maintheorem}

This is the behaviour of the maximum of $\binom d2$ independent Poisson variables of mean $\frac14$.

\subsection{Latin squares}\label{ss:latin}
A Latin square of order $n$ is a one-factorization of the complete bipartite graph $K_{n,n}$. Random Latin squares have been studied much more than random one-factorizations, and several of our questions come from there. Kwan, Sah and Sawhney \cite[Theorem~1.1]{KSS} proved that the number of intercalates is $(1+o(1))n^2/4$ with high probability. They ask for a better understanding of its mean and of its law, and expect a Gaussian limit with a standard deviation of order $n$ \cite[Section~1.1, p.~3]{KSS}. Kopfov\'a, Kwan, Montgomery and Petrova \cite{KKMP} recently obtained the asymptotic probability that a fixed partial Latin square is contained in a random one, with the analogues of Theorems~\ref{thm:two} and~\ref{thm:patterns}; they also obtain the asymptotic value of $\E X_P$, which we do not. They state that the law of the fluctuations of the number of intercalates is not known, that it is presumably Gaussian with variance $(\frac14+o(1))n^2$, and that their method would need a relative precision $o(n^{-2})$ in the probabilities of small configurations \cite[Section~1.5, p.~5]{KKMP}. In an update on the same page they report that an AI model seems to be able to answer the questions of their list, and that they plan to verify these proofs and to explore how to disseminate the ideas; we have not seen them. These questions concern Latin squares; none of them is answered here. For subsquares of order at least $4$, the analogue of Theorem~\ref{thm:sub} is a theorem of Allsop and Wanless \cite{AW}.

We found no earlier result on the statistics above for one-factorizations of $K_N$. The method of this paper does not need precise probabilities of small configurations under the uniform law. Section~\ref{ss:latinremark} explains what it would give for Latin squares, under a hypothesis that we have not verified.

\subsection{The input}\label{ss:input}
Our results rest on one theorem from our earlier paper \cite{OF}. Let $\Qlaw$ be the law of the \emph{sequential construction}: $M_{t+1}$ is chosen uniformly at random among the perfect matchings of the graph $G_t$ formed by the edges which are not in $M_1\cup\dots\cup M_t$. If $G_t$ has no perfect matching the construction fails, and we put a failure symbol in place of the remaining rounds; for $N$ large this cannot happen in the range of $t$ in which we use $\Qlaw$ (Section~\ref{ss:conventions}). Let $b=\lfloor N^{1/200}\rfloor$ and let $\Ent=\Ent_N$ be the relative entropy of the law of $(M_1,\dots,M_{d-b})$ under $\U$ with respect to its law under $\Qlaw$.

\begin{theorem}[\cite{OF}]\label{thm:input}
As $N\to\infty$, $\Ent_N\to0$. Consequently, for every fixed $\eta<1$ the total variation distance between the laws of $(M_1,\dots,M_{\lfloor\eta N\rfloor})$ under $\U$ and under $\Qlaw$ tends to zero.
\end{theorem}

The first assertion is proved in \cite[Section~12]{OF}, and the second, which follows from it by Pinsker's inequality, is a part of \cite[Theorem~B]{OF}. No rate of convergence is used in this paper. \leanstatus

\subsection{Organisation}
Section~\ref{sec:idea} explains the idea on Theorem~\ref{thm:clt}. Sections~\ref{sec:matchings} and~\ref{sec:process} contain the tools: uniform perfect matchings of a nearly complete graph, and the first rounds of the sequential construction. Sections~\ref{sec:opposite} to~\ref{sec:blocks} prove a central limit theorem for these first rounds. The limit law of Theorem~\ref{thm:clt} is proved in Section~\ref{sec:limit} and the formula for the mean in Section~\ref{sec:mean}. Theorems~\ref{thm:sub}, \ref{thm:two}, \ref{thm:patterns} and~\ref{thm:max} are proved in Section~\ref{sec:patterns}. Their proofs need only Section~\ref{sec:matchings} up to Lemma~\ref{lem:first}, Section~\ref{ss:conf} and, for Theorem~\ref{thm:patterns}(c), the truncation argument of Section~\ref{sec:limit}. Theorems~\ref{thm:unions} and~\ref{thm:deficit} are proved in Section~\ref{sec:unions}, with the same tools and with Theorems~\ref{thm:sub} and~\ref{thm:patterns}. Section~\ref{sec:numerics} compares the results with exact and simulated data, and Section~\ref{sec:remarks} discusses what is not proved.

\section{The idea}\label{sec:idea}

\subsection{Why the uniform law is difficult}
Under the sequential law $\Qlaw$ a statistic like $X$ can be followed round by round. By Theorem~\ref{thm:input} the two laws $\U$ and $\Qlaw$ are close, but this has two limits. The last rounds are not covered: there the graph $G_t$ is sparse and the comparison fails. And the total variation distance is only $o(1)$, without a rate. So one cannot compare means, since $X$ can be as large as a constant times $N^3$ on an event of small probability. Nor can one compute $\Var X$ from the joint law of four rounds, since that would require an error $o(N^{-2})$.

\subsection{Exchangeability}
Under $\U$ the rounds are exchangeable: permuting the colours does not change the law. Cut the set of colours into $K$ blocks $J_1,\dots,J_K$ of about $N/K$ colours, where $K$ is a large constant, and write
\[
 X=\sum_{1\le a\le b\le K}X[a,b],
\]
where $X[a,b]$ is the sum of the $X_{ik}$ over the pairs of one colour of $J_a$ and one of $J_b$.
The variable $X[a,b]$ depends on two blocks only. By exchangeability its law is that of $X[1,2]$, which is a function of the first $2N/K$ rounds, and for these rounds $\U$ may be replaced by $\Qlaw$. More generally, a product of $k$ of these variables involves at most $2k$ blocks, so its law is determined by the first $2kN/K$ rounds. If we know the joint law of the block variables in the first $\kappa N$ rounds, where $\kappa>0$ is an arbitrarily small constant, then we know all the moments of order at most $\kappa K/2$ of the sum over \emph{all} pairs of blocks. Letting $K\to\infty$ we obtain all the moments. The last rounds need no separate treatment, because each of them can be moved to the front.

Under $\U$ the moments of $X$ may be dominated by rare events, so we truncate: each variable $(X[a,b]-c[a,b])/N$, where $c[a,b]$ is a suitable centre, is replaced by its truncation at a large constant $L$. This changes the sum with small probability, and a product of bounded continuous functions is controlled by convergence in law. No information on the tails of $X$ under $\U$ is needed.

\subsection{What remains to be done}
It remains to prove a central limit theorem for the block variables under $\Qlaw$, in the first $\kappa N$ rounds. There the graph $G_t$ is nearly complete, which makes everything explicit. When the round $M_{t+1}$ is added, the number of new two-coloured four-cycles has conditional mean about $t/4$ and conditional variance about $t/4$. The sum of the centred increments is a martingale, and a standard theorem applies. The delicate point is the sum of the conditional means: it must be deterministic up to $o(N)$, so each conditional mean, which is of order $N$, must be deterministic up to $o(1)$. This requires
\begin{itemize}
\item the probability that two given edges lie in a uniform perfect matching of $G_t$, with a relative error $o(1/N)$ (Section~\ref{sec:matchings});
\item the number of pairs of edges of $G_t$ which would form a four-cycle with an earlier round, a quantity of order $N^3$, up to an error $o(N^2)$ (Section~\ref{sec:opposite}).
\end{itemize}
The second point is obtained by following this number itself during the construction. It satisfies a linear recursion, which damps its fluctuations.

For the other theorems, precise conditional means are not needed: it is enough to combine exchangeability with moments under $\Qlaw$: first and second moments for Theorem~\ref{thm:sub} and Theorem~\ref{thm:patterns}(a),(b), factorial moments for the Poisson limits and for Theorem~\ref{thm:max}. For instance, if a rare structure uses five colours, these colours lie in at most five blocks. So it suffices to show that it is unlikely to appear in the first $5N/K$ rounds, and to take a union bound over the $\binom K5$ sets of five blocks, a number that does not depend on $N$. In the same way, a statement on \emph{all} the sets of $r$ rounds, for fixed $r$, follows if under $\Qlaw$ the mean number of exceptional sets among the first rounds tends to zero; this is how Theorem~\ref{thm:unions} is proved.

\subsection{Conventions}\label{ss:conventions}
The constant $\kappa\in(0,\frac1{100})$ is absolute. It is chosen small enough for a finite number of requirements which will be indicated. We put $\tau=\lfloor\kappa N\rfloor$. For $t\le\tau$,
\[
 F_t=M_1\cup\dots\cup M_t,\qquad G_t=K_N\setminus F_t,\qquad j=d-t,\qquad q=\frac tN .
\]
So $F_t$ is $t$-regular and $G_t$ is $j$-regular with $j\ge(1-\kappa)N-1$. In particular $G_t$ has a perfect matching, by Dirac's theorem. Let $\past_t$ be the $\sigma$-field generated by $M_1,\dots,M_t$. We speak of a \emph{history} for a possible value of $(M_1,\dots,M_t)$. Constants $C$ are absolute, or depend only on sizes which are fixed in the statement; they may change from line to line. They do not depend on $t\le\tau$, nor on $\kappa$ as long as $\kappa<\frac1{100}$, so that a condition like $C\kappa\le\e^{-2}$ can be imposed on $\kappa$. Statements are for $N$ large.

In a graph $H$ let $N_H(v)$ be the set of neighbours of $v$. For distinct vertices we write $\codeg_t(u,v)=|N_{F_t}(u)\cap N_{F_t}(v)|$ and $\codeg_t(u,v,w)=|N_{F_t}(u)\cap N_{F_t}(v)\cap N_{F_t}(w)|$. The indicator that $xy$ is an edge of $H$ is $\ind_H(xy)$, with $\ind_H(xx)=0$. The symbol $\dett$ stands for a quantity which depends only on $N$, $t$ and the sets of colours under consideration, not on the history; it may change from one occurrence to the next.

\section{Perfect matchings of nearly complete graphs}\label{sec:matchings}

For a graph $\Gamma$ with a perfect matching let $M$ be uniform on its perfect matchings, and $\pi_\Gamma(e)=\PP(e\in M)$ for an edge $e$. For a set $V'$ of vertices, $\Gamma-V'$ is the graph induced on the other vertices; for an edge $e=uv$ we write $\Gamma-e$ for $\Gamma-\{u,v\}$. Given that $M$ contains $e$, the rest of $M$ is uniform on the perfect matchings of $\Gamma-e$, so the probability that $M$ contains several edges is a product of values of $\pi$ in smaller and smaller graphs.

\subsection{First order}

\begin{lemma}\label{lem:crude}
Let $\Gamma$ be a graph on $N'$ vertices, with a perfect matching, in which every vertex has at most $\nu$ non-neighbours other than itself, and suppose $N'-2-2\nu>0$. Then $\pi_\Gamma(e)\le(N'-2-2\nu)^{-1}$ for every edge $e$.
\end{lemma}
\begin{proof}
Let $e=uv$. If $M\ni uv$, consider the oriented edges $(x,y)$ of $M\setminus\{uv\}$ such that $ux$ and $vy$ are edges of $\Gamma$. There are $N'-2$ oriented edges; at most $\nu$ of them have $x$ not adjacent to $u$, and at most $\nu$ have $y$ not adjacent to $v$. For each of the others, $M'=M-uv-xy+ux+vy$ is a perfect matching of $\Gamma$. The triple $(M',u,v)$ determines $x$ and $y$, the partners of $u$ and $v$, hence $M$. So $N'-2-2\nu$ times the number of perfect matchings containing $uv$ is at most the number of all perfect matchings.
\end{proof}

The next identity is the basis of all precise estimates. Let $v\ne v'$ be two neighbours of $u$ in $\Gamma$, and put
\[
 \Delta=N_\Gamma(v)\setminus(N_\Gamma(v')\cup\{v'\}),\qquad \Delta'=N_\Gamma(v')\setminus(N_\Gamma(v)\cup\{v\}).
\]
Then
\begin{equation}\label{eq:switch}
 \pi_\Gamma(uv)(1-\sigma')=\pi_\Gamma(uv')(1-\sigma),\qquad
 \sigma'=\sum_{x\in \Delta'}\pi_{\Gamma-uv}(v'x),\quad \sigma=\sum_{x\in\Delta}\pi_{\Gamma-uv'}(vx).
\end{equation}
Indeed, let $x$ be the partner of $v'$ in a perfect matching $M\ni uv$. Then $x\notin\{u,v\}$, and either $x\in \Delta'$ or $x$ is a common neighbour of $v$ and $v'$. In the second case $M-uv-v'x+uv'+vx$ is a perfect matching containing $uv'$, in which the partner of $v$ is a common neighbour of $v$ and $v'$; this is a bijection. So the probability that $uv\in M$ and the partner of $v'$ is not in $\Delta'$ equals the probability that $uv'\in M$ and the partner of $v$ is not in $\Delta$. This is \eqref{eq:switch}. We shall also use
\begin{equation}\label{eq:BB}
 |\Delta'|-|\Delta|=\deg_\Gamma(v')-\deg_\Gamma(v).
\end{equation}

\begin{lemma}\label{lem:first}
There is a constant $C$ with the following property. Let $\Gamma$ be a graph on an even number $N'\in[N/2,N]$ of vertices, in which every vertex has at most $\kappa N$ non-neighbours other than itself. Suppose that $|\deg_\Gamma(v)-D|\le r$ for all $v$, where $D$ is a real number and $0\le r\le N/200$. Then $|D\,\pi_\Gamma(e)-1|\le C(r+1)/N$ for every edge $e$.
\end{lemma}
\begin{proof}
Let $m_*=\lceil\log N\rceil$. For $0\le m\le m_*$ let $\mathcal C_m$ be the class of the graphs $\Gamma$ on an even number $N'\in[N/2-2m,N]$ of vertices, with at most $\kappa N$ non-neighbours at each vertex, and with a number $D=D(\Gamma)$ such that $|\deg_\Gamma(v)-D|\le r+2m$ for all $v$. Such a graph has a perfect matching by Dirac's theorem, and $\pi_\Gamma\le3/N$ by Lemma~\ref{lem:crude}. Removing the two ends of an edge lowers every degree by $0$, $1$ or $2$, so it leads from $\mathcal C_m$ to $\mathcal C_{m+1}$, with $D-2$ in place of $D$. Let $\eta_m$ be the supremum of $|D\,\pi_\Gamma(e)-1|$ over $\mathcal C_m$ and over the edges.

In \eqref{eq:switch}, $|\Delta|,|\Delta'|\le\kappa N$, hence $\sigma,\sigma'\le3\kappa$. So $\pi_\Gamma(uv)/\pi_\Gamma(uv')$ lies between $1-3\kappa$ and $(1-3\kappa)^{-1}$. Since $\sum_{v'\in N_\Gamma(u)}\pi_\Gamma(uv')=1$, it follows that $\pi_\Gamma(uv)$ is $\deg_\Gamma(u)^{-1}$ up to such a factor, and $\eta_m\le\frac12$ for all $m\le m_*$.

Now let $m<m_*$. By \eqref{eq:BB} and the definition of $\eta_{m+1}$,
\[
 \sigma'-\sigma=\frac{|\Delta'|-|\Delta|}{D-2}+O(\kappa\,\eta_{m+1})=O\Bigl(\frac{r+m+1}N\Bigr)+O(\kappa\,\eta_{m+1}).
\]
So $\pi_\Gamma(uv)/\pi_\Gamma(uv')=1+O(\frac{r+m+1}N)+O(\kappa\,\eta_{m+1})$, and averaging over $v'\in N_\Gamma(u)$ gives
\[
 \eta_m\le C\,\frac{r+m+1}N+C\kappa\,\eta_{m+1}.
\]
Here $C$ does not depend on $\kappa<\frac1{100}$, and $\kappa$ is chosen such that $C\kappa\le\e^{-2}$. Iterating $m_*$ times, $\eta_0\le C'\frac{r+1}N+\frac12\e^{-2m_*}\le C''\frac{r+1}N$.
\end{proof}

\subsection{Second order}
We now apply this to $\Gamma=G_t$ and to the graphs obtained from it by removing a few vertices. The history enters through the graph $F=F_t$. We say that $\Reg(t)$ holds if, for all distinct vertices $u,v,w$,
\begin{equation}\label{eq:reg}
 |\codeg_t(u,v)-q^2N|\le N^{0.6}\qquad\text{and}\qquad|\codeg_t(u,v,w)-q^3N|\le N^{0.6}.
\end{equation}
For a matching $S\subset G_t$ let $e_F(S)$ be the number of edges of $F$ which join two different edges of $S$.

\begin{lemma}\label{lem:second}
Let $k$ be fixed, $t\le\tau$, and let $S\subset G_t$ be a set of $k$ disjoint edges. Let $M$ be a uniform perfect matching of $G_t$.
\begin{enumerate}
\item[(a)] For every history,
$\displaystyle\ \PP(S\subset M)=j^{-k}\Bigl(1+\frac{k(k-1)-e_F(S)}j+O_k\Bigl(\frac{t+1}{N^2}\Bigr)\Bigr).$
\item[(b)] If $\Reg(t)$ holds, then
$\displaystyle\ \PP(S\subset M)=j^{-k}\Bigl(1+\frac{k(k-1)(1+q)-e_F(S)}j+O_k\bigl(N^{-1.4}\bigr)\Bigr).$
\end{enumerate}
\end{lemma}

For $k=1$, (b) says that every edge of $G_t$ is in $M$ with probability $j^{-1}(1+O(N^{-1.4}))$. For $k=2$ the correction of order $1/N$ depends on the pair of edges only through the number of edges of $F$ between them.

\begin{proof}[Proof of (b)]
For a set $V'$ of $2m$ vertices let $\Gamma=G_t-V'$ and $f(x)=|N_F(x)\cap V'|$. Then
\begin{equation}\label{eq:degGamma}
 \deg_\Gamma(x)=j-2m+f(x).
\end{equation}
Let $m_1=\lceil\log N\rceil+k$, and for $m\le m_1$ let $\theta_m$ be the supremum, over $V'$ and over the edges $uv$ of $\Gamma$, of
\[
 \Bigl|\,j\,\pi_\Gamma(uv)-1-\frac{2m(1+q)-f(u)-f(v)}j\,\Bigr| .
\]
Lemma~\ref{lem:first} with $D=j$ and $r=2m$ gives $\theta_m\le C(m+1)/N$. We show that for $m<m_1$
\begin{equation}\label{eq:thetarec}
 \theta_m\le C(m+1)^2N^{-1.4}+C\kappa\,\theta_{m+1}.
\end{equation}

Let $v,v'$ be distinct neighbours of $u$ in $\Gamma$, and let $\Delta,\Delta'$ be as in \eqref{eq:switch}. A vertex of $\Delta'$ is not adjacent to $v$ in $G_t$, so $\Delta'=N_F(v)\setminus(N_F(v')\cup V'\cup\{v'\})$. By \eqref{eq:reg},
\[
 |\Delta'|=q(1-q)N+O(N^{0.6}+m),\qquad |\Delta|=q(1-q)N+O(N^{0.6}+m),
\]
and $|\Delta'|-|\Delta|=f(v')-f(v)$ by \eqref{eq:BB} and \eqref{eq:degGamma}. We estimate $\sigma'$ with the definition of $\theta_{m+1}$, applied to $V''=V'\cup\{u,v\}$. Let $f''(x)=|N_F(x)\cap V''|$. As $u$ is adjacent to $v$ and $v'$ in $G_t$, we have $f''(v')=f(v')+\ind_F(vv')$, and for $x\in \Delta'$ we have $f''(x)=f(x)+\ind_F(xu)+1$. Moreover
\[
 \sum_{x\in \Delta'}f''(x)=|\Delta'|+\sum_{w\in V'\cup\{u\}}|N_F(w)\cap \Delta'|=|\Delta'|+(2m+1)q^2(1-q)N+O\bigl((m+1)(N^{0.6}+m)\bigr),
\]
because $|N_F(w)\cap N_F(v)|-|N_F(w)\cap N_F(v)\cap N_F(v')|=(q^2-q^3)N+O(N^{0.6})$. Therefore
\begin{multline*}
 j\sigma'=|\Delta'|\Bigl(1+\frac{2(m+1)(1+q)-f(v')-\ind_F(vv')-1}j\Bigr)-\frac{(2m+1)q^2(1-q)N}j\\
 +O\bigl((m+1)^2N^{-0.4}\bigr)+O(\kappa N\theta_{m+1}).
\end{multline*}
The same formula holds for $j\sigma$, with $\Delta$ and $f(v)$ instead of $\Delta'$ and $f(v')$. We subtract. The term with $q^2(1-q)$ disappears, the terms common to both brackets are multiplied by $|\Delta'|-|\Delta|=O(m)$, and
\[
 |\Delta'|f(v')-|\Delta|f(v)=q(1-q)N\bigl(f(v')-f(v)\bigr)+O(mN^{0.6}+m^2).
\]
Since $j=(1-q)N-1$, we obtain
\begin{equation}\label{eq:diff}
 j(\sigma'-\sigma)=(1-q)\bigl(f(v')-f(v)\bigr)+O\bigl((m+1)^2N^{-0.4}\bigr)+O(\kappa N\theta_{m+1}).
\end{equation}
Also $\sigma=|\Delta|/j+O((m+1)/N)=q+O((m+1)N^{-0.4})$. So the factor $1-q$ in \eqref{eq:diff} cancels in
\[
 \frac{\pi_\Gamma(uv')}{\pi_\Gamma(uv)}=\frac{1-\sigma'}{1-\sigma}=1-\frac{\sigma'-\sigma}{1-\sigma}
 =1-\frac{f(v')-f(v)}j+O\bigl((m+1)^2N^{-1.4}\bigr)+O(\kappa\,\theta_{m+1}).
\]
Finally we sum over $v'\in N_\Gamma(u)$. By \eqref{eq:reg},
\[
 \sum_{v'\in N_\Gamma(u)}f(v')=\sum_{w\in V'}|N_F(w)\cap N_\Gamma(u)|=2mq(1-q)N+O(mN^{0.6}+m^2),
\]
and with \eqref{eq:degGamma}
\[
 \frac1{\pi_\Gamma(uv)}=j-2m+f(u)+f(v)-2mq+O\bigl((m+1)^2N^{-0.4}\bigr)+O(\kappa N\theta_{m+1}).
\]
This is \eqref{eq:thetarec}. Again $C$ does not depend on $\kappa$, and we may suppose $C\kappa\le\e^{-2}$. Iterating \eqref{eq:thetarec} from $m\le k$ up to $m_1$, where $\theta_{m_1}\le1$, gives $\theta_m=O_k(N^{-1.4})$ for $m\le k$.

Let $S=\{e_1,\dots,e_k\}$. The probability that $S\subset M$ is the product of the values $\pi_{\Gamma_i}(e_i)$, where $\Gamma_i$ is obtained from $G_t$ by removing the ends of $e_1,\dots,e_{i-1}$. For $\Gamma_i$ we have $m=i-1$, and $f(u)+f(v)$ is the number of edges of $F$ between $e_i=uv$ and the previous edges. Since $\sum_{i\le k}2(i-1)=k(k-1)$, the product is the right side of (b).
\end{proof}
\begin{proof}[Proof of (a)]
We argue in the same way for $m\le k$ only, without \eqref{eq:reg}. By Lemma~\ref{lem:first}, $j\,\pi_{\Gamma-uv}(v'x)=1+O_k(1/N)$, and now $|\Delta|,|\Delta'|\le t$. So $\sigma=O(t/N)$ and $j(\sigma'-\sigma)=f(v')-f(v)+O_k(t/N)$. Since $\sum_{v'\in N_\Gamma(u)}f(v')\le2mt$, the same summation gives $1/\pi_\Gamma(uv)=j-2m+f(u)+f(v)+O_k((t+1)/N)$. Multiply as before.
\end{proof}

\subsection{Centred moments}
For an edge $e$ of $G_t$ let $\cz_e=\ind_{\{e\in M\}}-1/j$, where $M=M_{t+1}$ is uniform on the perfect matchings of $G_t$.

\begin{lemma}\label{lem:centred}
Let $e_1,\dots,e_r$ be distinct edges of $G_t$ with $r\le8$, let $1\le k_1,\dots,k_r\le8$, and let $s$ be the number of indices $i$ such that $k_i=1$ and $e_i$ has no common vertex with the other $e_l$. Then for every history
\[
 \Bigl|\E\Bigl[\prod_{i=1}^r\cz_{e_i}^{k_i}\Bigm|\past_t\Bigr]\Bigr|\le CN^{-r-\omega(s)},\qquad \omega(0)=0,\quad\omega(s)=1\ (s\ge1).
\]
If $\Reg(t)$ holds, one can take $\omega(s)=1.4$ for $s\ge3$.
\end{lemma}
\begin{proof}
From $\cz_e^2=(1-\frac2j)\cz_e+\frac1j(1-\frac1j)$ we get $\cz_e^k=a_k\cz_e+b_k$ with $|a_k|\le C$ and $|b_k|\le C/N$ for $2\le k\le8$. Expanding, we are led to products over sets $H$ of distinct edges which contain the $s$ isolated edges, each edge that disappears being paid by a factor $C/N$. So let all exponents be $1$ and let $H=\{e_1,\dots,e_r\}$. Then
\[
 \E\Bigl[\prod_{e\in H}\cz_e\Bigm|\past_t\Bigr]=\sum_{S\subset H}\Bigl(-\frac1j\Bigr)^{|H\setminus S|}\PP(S\subset M\mid\past_t),
\]
and only matchings $S$ contribute. By Lemma~\ref{lem:second}, $\PP(S\subset M)=j^{-|S|}(1+c(S)/j+\eps_S)$, where $c(S)$ is a sum of terms attached to the pairs of edges of $S$, and $\eps_S$ is $O(1/N)$ in general and $O(N^{-1.4})$ under $\Reg(t)$. Let $I$ be the set of the $s$ isolated edges and write $S=S_1\sqcup S_2$ with $S_1\subset I$ and $S_2\subset H\setminus I$. For fixed $S_2$ every $S_1$ is allowed. The alternating sum over $S_1$ of the constant term vanishes if $s\ge1$. The alternating sum of $c(S)$, a polynomial of degree at most $2$ in the indicators of the elements of $S_1$, vanishes if $s\ge3$.
\end{proof}

\begin{lemma}\label{lem:linear}
For every history, all real weights $(w_e)$ on the edges of $G_t$ and every constant $\bar w$,
\[
 \Var\Bigl(\sum_{e\in M_{t+1}}w_e\Bigm|\past_t\Bigr)\le\frac CN\sum_{e\in G_t}(w_e-\bar w)^2 .
\]
\end{lemma}
\begin{proof}
A perfect matching has $n$ edges, so subtracting $\bar w$ from all weights changes the sum by a constant, and we may assume $\bar w=0$. The variance is at most $\sum_{e,e'}|w_ew_{e'}|\,|\E[\cz_e\cz_{e'}|\past_t]|$. By Lemma~\ref{lem:centred} the expectation is $O(N^{-1})$ if $e=e'$, $O(N^{-2})$ if $e$ and $e'$ share one vertex, and $O(N^{-3})$ if they are disjoint. For a given $e$ there are $1$, at most $2N$ and at most $N^2$ edges $e'$ of these kinds. Conclude with $2|w_ew_{e'}|\le w_e^2+w_{e'}^2$.
\end{proof}

\section{The first rounds of the sequential construction}\label{sec:process}

In this section and the next three, probabilities and expectations refer to the sequential law $\Qlaw$, for the rounds up to $\tau=\lfloor\kappa N\rfloor$.

\subsection{Regularity}

\begin{lemma}\label{lem:reg}
For $N$ large, $\Reg(t)$ holds for all $t\le\tau$ with probability at least $1-\exp(-N^{0.05})$.
\end{lemma}
\begin{proof}
Let $u\ne v$, $M=M_{t+1}$ and $F=F_t$. The partners $M(u)$ and $M(v)$ are different, so
\[
 \codeg_{t+1}(u,v)-\codeg_t(u,v)=\ind[M(u)\in N_F(v)]+\ind[M(v)\in N_F(u)].
\]
There are $t-\codeg_t(u,v)-\ind_F(uv)$ vertices $x\in N_F(v)$ with $ux\in G_t$, and each edge of $G_t$ has probability $j^{-1}(1+O(1/N))$ by Lemma~\ref{lem:first}. Let $g_t=t^2/N$ and $z_t=\codeg_t(u,v)-g_t$. Since $2(t-g_t)/j=2t/N+O(1/N)=g_{t+1}-g_t+O(1/N)$,
\[
 \E[z_{t+1}|\past_t]=\Bigl(1-\frac2j\Bigr)z_t+O\Bigl(\frac1N\Bigr),
\]
and $|z_{t+1}-z_t|\le4$. After multiplication by $\prod_{s<t}(1-2/(d-s))^{-1}$, which lies in $[1,C]$, this is a martingale with bounded increments up to a total error $O(1)$. By Azuma's inequality $|z_t|\le N^{0.55}$ except with probability $2\exp(-cN^{0.1})$.

For three vertices, $\codeg_{t+1}(u,v,w)-\codeg_t(u,v,w)$ is the sum of the indicators of the events $M(u)\in N_F(v)\cap N_F(w)$, $M(v)\in N_F(u)\cap N_F(w)$ and $M(w)\in N_F(u)\cap N_F(v)$, with conditional mean
\[
 \frac{1+O(1/N)}j\bigl(\codeg_t(v,w)+\codeg_t(u,w)+\codeg_t(u,v)-3\codeg_t(u,v,w)+O(1)\bigr).
\]
Let $g_t=t^3/N^2$. Then $3(q^2-q^3)N/j=3q^2+O(1/N)=g_{t+1}-g_t+O(1/N)$. As long as the codegrees of pairs are within $N^{0.55}$ of $q^2N$, the difference $z_t=\codeg_t(u,v,w)-g_t$ satisfies $\E[z_{t+1}|\past_t]=(1-3/j)z_t+O(N^{-0.45})$. The errors add up to $O(N^{0.55})$, and Azuma's inequality gives $|z_t|\le N^{0.6}$. Take a union bound over the vertices and over $t$.
\end{proof}

\subsection{Coloured configurations}\label{ss:conf}
A \emph{coloured configuration} is a finite set $H$ of distinct edges of $K_N$, each with a colour in $\{1,\dots,\tau\}$. It is \emph{compatible} if two edges of the same colour are always disjoint. We say that $H$ \emph{occurs} if every edge of $H$ belongs to the round given by its colour. An incompatible configuration does not occur.

\begin{lemma}\label{lem:conf}
Let $C_0$ and $k_0$ be fixed. If $H$ is a compatible configuration of $r\le C_0\log N$ edges with at most $k_0$ colours, then
\[
 \Qlaw(H\text{ occurs})=N^{-r}\Bigl(1+O\Bigl(\frac{r^2}N\Bigr)\Bigr).
\]
\end{lemma}
\begin{proof}
Let $H_s$ be the set of edges of $H$ with a colour larger than $s$, and suppose that $H_s\subset G_s$. We compute the probability, given $\past_s$, that $M_{s+1}$ contains the $h$ edges of $H$ of colour $s+1$ and none of $H_{s+1}$. Let $j=d-s$. If $h=0$ it is
\[
 1-\frac{|H_s|}j+O\Bigl(\frac{r^2}{N^2}\Bigr),
\]
by Lemma~\ref{lem:first} for one edge and Lemma~\ref{lem:crude} for two. If $h\ge1$ it is $j^{-h}(1+O(hr/N))$: use Lemma~\ref{lem:first} successively in graphs with at most $2h$ vertices removed, and Lemma~\ref{lem:crude} for the event that $M_{s+1}$ contains in addition an edge of $H_{s+1}$. Multiply over $s$. The first formula is $\prod_{e\in H_s}(1-\frac1j)$ up to a factor $1+O(r^2/N^2)$. So an edge of colour $s$ contributes
\[
 \prod_{i=0}^{s-2}\Bigl(1-\frac1{d-i}\Bigr)\cdot\frac1{d-s+1}=\frac1d ,
\]
and the errors multiply to $1+O(r^2/N)$.
\end{proof}

Thus an edge has any given colour with probability about $1/N$, and different edges behave as if they were independent. The next consequence gives laws of large numbers.

\begin{corollary}\label{cor:lln}
Let $P$ be a pattern, and let $\Phi$ be the number of pairs of injections of the vertices of $P$ into $[N]$ and of the colours of $P$ into $\{1,\dots,\tau\}$, where each colour is restricted to a given subset, such that the image of $P$ occurs. Then $\E\Phi=\Lambda N^{-e}(1+O(1/N))$, where $e$ is the number of edges of $P$ and $\Lambda$ the number of the pairs of injections. If $\ex(E')\ge1$ for all nonempty sets $E'$ of edges of $P$, then
\[
 \Var\Phi\le CN^{2\ex(P)-1}.
\]
The same holds if some vertices of $P$ are sent to prescribed vertices of $K_N$, no edge of $P$ joining two of them, provided that these vertices are not counted in $\ex(P)$ and in $\ex(E')$.
\end{corollary}
\begin{proof}
The first assertion is Lemma~\ref{lem:conf}. For the second, expand $\E\Phi^2$ over pairs of images. The union of two images occurs with probability zero if some edge has two colours in it, or if two different edges with a common vertex have the same colour. Otherwise it is a compatible configuration and Lemma~\ref{lem:conf} applies. In the following, a common vertex means a common vertex which is not prescribed. Pairs without a common vertex or colour contribute at most $\Lambda^2N^{-2e}(1+O(1/N))=(\E\Phi)^2(1+O(1/N))$, and $(\E\Phi)^2=O(N^{2\ex(P)})$. For pairs which have a common vertex or colour but no common coloured edge, the number of choices is smaller by a factor $O(1/N)$ and the probability is still $O(N^{-2e})$. If the set of common coloured edges corresponds to $E'\ne\varnothing$, with $v'$ vertices, not counting the prescribed ones, and $c'$ colours, the number of choices is smaller by a factor $O(N^{-v'-c'})$ and the probability is larger by a factor $N^{|E'|}$. So these pairs contribute $O(N^{2\ex(P)-\ex(E')})$. The prescribed vertices play no other role.
\end{proof}

\subsection{Linear recursions}
Several quantities will be followed with the next lemma.

\begin{lemma}\label{lem:rec}
Let $Z_t$, $0\le t\le\tau$, be $\past_t$-measurable with $|Z_t|\le N^{C}$ and $Z_0$ deterministic. Suppose that when $\Reg(t)$ holds
\[
 \E[Z_{t+1}|\past_t]=(1-\lambda_t)Z_t+\delta_t+\eps_t ,
\]
where $\lambda_t\in[0,C/N]$ and $\delta_t$ are deterministic, $\E[|\eps_t|\ind_{\Reg(t)}]\le\bar\eps$ and $\E[\Var(Z_{t+1}|\past_t)\ind_{\Reg(t)}]\le\bar v$. Let $z_0=Z_0$ and $z_{t+1}=(1-\lambda_t)z_t+\delta_t$. Then, for $t\le\tau$,
\[
 \E|Z_t-z_t|\le C\bigl(N\bar\eps+\sqrt{N\bar v}+N^{-10}\bigr).
\]
\end{lemma}
\begin{proof}
Let $D_{s+1}=Z_{s+1}-\E[Z_{s+1}|\past_s]$, let $\gamma_t=\prod_{s<t}(1-\lambda_s)^{-1}\in[1,C]$, and let $\chi_s$ be the indicator that $\Reg(s')$ holds for all $s'\le s$. On the event $\chi_{\tau}=1$,
\[
 \gamma_t(Z_t-z_t)=\sum_{s<t}\gamma_{s+1}\chi_s(\eps_s+D_{s+1}).
\]
Since $\chi_s$ is $\past_s$-measurable, the variables $\chi_sD_{s+1}$ are martingale differences, and the right side has mean absolute value at most $C(N\bar\eps+\sqrt{N\bar v})$. The complementary event has probability at most $\exp(-N^{0.05})$ by Lemma~\ref{lem:reg}, and there $|Z_t-z_t|\le N^{C}$. (The $z_t$ are polynomially bounded, because $\Reg(t)$ occurs with positive probability and so $\delta_t$ is polynomially bounded.)
\end{proof}

\section{Opposite edges}\label{sec:opposite}

\subsection{Four-cycles as pairs of edges}
Regard $M_i$ as an involution of the vertices. For an edge $e=xy\notin M_i$ let
\[
 \opp_i(e)=M_i(x)M_i(y).
\]
This is an involution without fixed points on the edges of $K_N\setminus M_i$, and $e$ and $\opp_i(e)$ are disjoint. If $M$ is a perfect matching disjoint from $M_i$, the four-cycles of $M\cup M_i$ correspond to the pairs $\{e,\opp_i(e)\}\subset M$: the vertices of the pair are joined by two edges of $M_i$. For $i\le t$ put
\[
 R_i(t)=\#\bigl\{\{e,\opp_i(e)\}\subset G_t\bigr\},\qquad V_i(t)=\#\bigl\{\{e,\opp_i(e)\}\subset F_t\setminus M_i\bigr\}.
\]
There are $n(n-1)$ pairs $\{e,\opp_i(e)\}$ in all, and $F_t\setminus M_i$ has $(t-1)n$ edges, so by inclusion and exclusion
\begin{equation}\label{eq:RV}
 R_i(t)=n(n-1)-(t-1)n+V_i(t)=n(n-t)+V_i(t).
\end{equation}

For a set $A\subset\{1,\dots,\tau\}$ of colours let $A_t=A\cap\{1,\dots,t\}$, $a_t=|A_t|$, and $R_A(t)=\sum_{i\in A_t}R_i(t)$, $V_A(t)=\sum_{i\in A_t}V_i(t)$. The number of four-cycles which the round $t+1$ forms with the rounds of $A_t$, and its conditional mean, are
\[
 Y_A(t+1)=\sum_{i\in A_t}X_{i,t+1},\qquad B_A(t)=\E[Y_A(t+1)|\past_t].
\]
A pair $p=\{xy,zw\}$ with $xz,yw\in M_i$ satisfies $e_F(p)=2+\ind_F(xw)+\ind_F(yz)$. By Lemma~\ref{lem:second}(a), for every history,
\begin{equation}\label{eq:Bcrude}
 B_A(t)=\frac{R_A(t)}{j^2}+O\Bigl(\frac{a_t(t+1)}{N^2}\Bigr).
\end{equation}
Indeed the correction $k(k-1)-e_F(p)=-\ind_F(xw)-\ind_F(yz)$ is nonzero for at most $tN$ pairs $p$ for each $i$. We expand in the centred indicators of Lemma~\ref{lem:centred}:
\begin{equation}\label{eq:LQ}
 Y_A(t+1)=\frac{R_A(t)}{j^2}+L_A+Q_A,\qquad
 L_A=\frac1j\sum_{e\in G_t}\bigl(a_t-c_A(e)\bigr)\cz_e,\qquad
 Q_A=\sum_{i\in A_t}\ \sum_{p=\{e,\opp_i(e)\}\subset G_t}\cz_e\cz_{\opp_i(e)},
\end{equation}
where, for $e\in G_t$,
\[
 c_A(e)=\#\{i\in A_t:\opp_i(e)\in F_t\}.
\]

\begin{lemma}\label{lem:varall}
For every history, $\Var(Y_A(t+1)|\past_t)\le CN$.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:linear}, $\Var(L_A|\past_t)\le CN^{-2}\cdot N^{-1}\cdot N^2a_t^2\le CN$. We bound $\E[Q_A^2|\past_t]$, a sum over two elements $(i,p)$ and $(i',p')$, by Lemma~\ref{lem:centred} with $\omega(s)=1$ for $s\ge1$. There are at most $N^3$ elements $(i,p)$.
\begin{itemize}
\item $p=p'$. A pair $p$ belongs to at most two colours. The contribution is $O(N^3\cdot N^{-2})$.
\item $p$ and $p'$ have exactly one common edge. There are $O(N^4)$ choices (the edge, $i$ and $i'$), and three distinct edges: $O(N^4\cdot N^{-3})$.
\item $p$ and $p'$ have no common vertex: $O(N^6\cdot N^{-5})$.
\item $p$ and $p'$ have no common edge and exactly one common vertex. Given $(i,p)$ there are $O(N)$ choices for $i'$ and $O(N)$ for the edge of $p'$ at the common vertex; the other edge of $p'$ is then determined. Two of the four edges are isolated: $O(N^5\cdot N^{-5})$.
\item $p$ and $p'$ have no common edge and at least two common vertices $v_1,v_2$. In the graph formed by $p'$ and the two edges of $M_{i'}$ which join its edges, a four-cycle, $v_1$ and $v_2$ are joined by an edge of $p'$, or by an edge of $M_{i'}$, or are opposite. In the second case $i'$ is determined and one vertex is free. In the first and third cases $i'$ is free, and then $p'$ is determined. So there are $O(N)$ choices for $(i',p')$: $O(N^4\cdot N^{-4})$.\qedhere
\end{itemize}
\end{proof}

\subsection{Pairs of new edges closed by old ones}
We need a second statistic of the new round $M=M_{t+1}$. Let $V^*=V^*(t+1)$ be the number of four-cycles with two opposite edges in $M$ and the two others in $F=F_t$ (of any colours). This is also $V_{t+1}(t+1)$. Such a cycle is given by four vertices $(x,y,a,b)$ with $xy,ab\in F$ and $xa,yb\in M$, and by four such quadruples. Let
\[
 \Omega=\#\{(x,y,a,b):\ xy,ab\in F,\ xa,yb\in G_t\}.
\]
If $\A$ denotes the adjacency matrix of $F$, inclusion and exclusion on the conditions $xa\in G_t$ and $yb\in G_t$ gives
\begin{equation}\label{eq:W}
 \Omega=t^2N^2-2t^2(t+1)N+\tr\A^4+2\tr\A^3+tN .
\end{equation}
Here $t^2(t+1)N$ counts the quadruples with $a=x$ or $xa\in F$, and $\tr(\A(\A+I)\A(\A+I))$ those which violate both conditions.

\begin{lemma}\label{lem:Vstar}
Suppose that $\Reg(t)$ holds. Then $\Var(V^*|\past_t)\le CN^{2.6}$ and
\[
 \E[V^*|\past_t]=\frac{\Omega}{4j^2}\Bigl(1+\frac{2q}j\Bigr)-\frac{\Omega'}{2j^3}+O(N^{0.6}),\qquad \Omega'=\sum_{(x,b):\,xb\in F}\bigl(t-1-\codeg_t(x,b)\bigr)^2 .
\]
\end{lemma}
\begin{proof}
\emph{Mean.} For $S=\{xa,yb\}$ we have $e_F(S)=2+\ind_F(xb)+\ind_F(ya)$. Apply Lemma~\ref{lem:second}(b) with $k=2$ to the $\Omega/4$ cycles, and note that $\Omega=O(N^4)$. By symmetry the sums of $\ind_F(xb)$ and of $\ind_F(ya)$ over the quadruples are equal. The first is the number of quadruples with $xy,ab,xb\in F$ and $xa,yb\in G_t$: for given $x,b$ the vertex $y$ runs over $N_F(x)\setminus(N_F(b)\cup\{b\})$ and $a$ over $N_F(b)\setminus(N_F(x)\cup\{x\})$. So it is $\Omega'$.

\emph{Variance.} Expanding as in \eqref{eq:LQ}, $V^*=h_t+\frac1j\sum_ew_e\cz_e+\sum\cz_e\cz_{e'}$, where $h_t$ is a function of the history, the last sum is over the $\Omega/4$ cycles, $e,e'$ being their two edges in $G_t$, and $w_e$ is the number of the cycles which contain $e$. For $e=xa$,
\begin{align*}
 w_e&=\#\{(y,b):y\in N_F(x),\ b\in N_F(a),\ yb\in G_t\}\\
 &=t^2-\codeg_t(x,a)-\sum_{y\in N_F(x)}\codeg_t(y,a)=t^2-tq^2N+O(N^{1.6}).
\end{align*}
By Lemma~\ref{lem:linear} the linear part has variance $O(N^{-2}\cdot N^{-1}\cdot N^2\cdot N^{3.2})=O(N^{2.2})$. The second moment of the quadratic part is a sum over two cycles, with edges $e,e'$ and $f,f'$ in $G_t$. We use Lemma~\ref{lem:centred}. If the two pairs of edges coincide: $O(N^4\cdot N^{-2})$. If they have exactly one common edge: $O(N^6\cdot N^{-4})$ when the two other edges are disjoint, and $O(N^5\cdot N^{-3})$ when they meet. If they have no common edge: $O(N^8\cdot N^{-5.4})$ when the four edges are disjoint, $O(N^7\cdot N^{-5})$ when there is exactly one common vertex, and $O(N^6\cdot N^{-4})$ otherwise. The largest of these bounds is $N^{2.6}$.
\end{proof}

\subsection{All four-cycles of \texorpdfstring{$F_t$}{F\_t}}

\begin{lemma}\label{lem:squares}
Let $S_t$ be the number of four-cycles in $F_t$, whatever their colours. There are deterministic numbers $s_t$ such that $\E|S_t-s_t|\le CN^{2.6}$ for $t\le\tau$.
\end{lemma}
\begin{proof}
Let $p_3(x,y)$ be the number of paths with three edges of $F=F_t$ from $x$ to $y$. A new four-cycle contains one or two edges of $M=M_{t+1}$, so
\[
 S_{t+1}=S_t+\sum_{xy\in M}p_3(x,y)+V^* .
\]
Suppose that $\Reg(t)$ holds. Counting the paths by their middle edge, and removing those whose ends are joined in $F$,
\[
 \sum_{xy\in G_t}p_3(x,y)=\sum_{xy\in F}\bigl((t-1)^2-\codeg_t(x,y)\bigr)-4S_t=\dett-4S_t+O(N^{2.6}).
\]
As $p_3\le t^2$ and every edge of $G_t$ has probability $j^{-1}+O(N^{-2.4})$, the conditional mean of $\sum_{xy\in M}p_3(x,y)$ is $\dett-\frac4jS_t+O(N^{1.6})$. In \eqref{eq:W}, $\tr\A^4=t^2N+\sum_{x\ne y}\codeg_t(x,y)^2=\dett+O(N^{3.6})$ and $\tr\A^3=O(N^3)$, so $\E[V^*|\past_t]=\dett+O(N^{1.6})$ by Lemma~\ref{lem:Vstar}.

For the variance, if $xy\in G_t$ then $p_3(x,y)=\sum_{a\in N_F(x)}\codeg_t(a,y)=tq^2N+O(N^{1.6})$. By Lemma~\ref{lem:linear} the first sum has conditional variance $O(N^{-1}\cdot N^2\cdot N^{3.2})=O(N^{4.2})$, and $\Var(V^*|\past_t)=O(N^{2.6})$. Lemma~\ref{lem:rec} applies with $\lambda_t=4/j$, $\bar\eps=CN^{1.6}$ and $\bar v=CN^{4.2}$.
\end{proof}

\subsection{Pairs of opposite edges in \texorpdfstring{$F_t$}{F\_t}}

\begin{lemma}\label{lem:cA}
$\displaystyle \E\sum_{e\in G_t}\bigl(c_A(e)-a_tq\bigr)^2\le CN^3$ for all $t\le\tau$ and $A\subset\{1,\dots,\tau\}$.
\end{lemma}
\begin{proof}
For $x\ne y$, $c_A(xy)$ is the number of quadruples $(i,k,z,w)$ with $i\in A_t$, $k\le t$, $xz,yw\in M_i$ and $zw\in M_k$. This is a count of images of a pattern with two prescribed vertices $x,y$, for which the excess is $1$ for all three edges and at least $1$ for every nonempty subset. By Corollary~\ref{cor:lln} its mean is $a_t(t-1)N^2\cdot N^{-3}(1+O(\frac1N))=a_tq+O(1)$ and its variance is $O(N)$. Sum over $x,y$.
\end{proof}

\begin{proposition}\label{prop:VA}
For $A\subset\{1,\dots,\tau\}$ there are deterministic numbers $v_A(t)$ such that, for $t\le\tau$,
\[
 \E|V_A(t)-v_A(t)|\le CN^{1.8}.
\]
Moreover $\E V_A(t)=\frac14a_tt^2+O(a_t(t+1))$.
\end{proposition}
\begin{proof}
\emph{Second assertion.} $V_i(t)$ is a quarter of the number of $(x,y,z,w)$ with $xz,yw\in M_i$ and $xy,zw\in F_t\setminus M_i$. There are $N^4(1+O(\frac1N))$ quadruples of distinct vertices and $(t-1)^2$ pairs of colours for $xy$ and $zw$, and each configuration has probability $N^{-4}(1+O(\frac1N))$.

\emph{Recursion.} When the round $M=M_{t+1}$ is added, a pair $\{e,\opp_i(e)\}$ with $i\in A_t$ may be completed by one edge of $M$ or consist of two edges of $M$, and if $t+1\in A$ there is a new term $V_{t+1}(t+1)=V^*$. So
\[
 V_A(t+1)=V_A(t)+\sum_{e\in M}c_A(e)+Y_A(t+1)+\ind_{t+1\in A}V^* .
\]
Suppose that $\Reg(t)$ holds. We compute the conditional means.

(i) Each $i\in A_t$ gives $|F_t\setminus M_i|-2V_i(t)$ edges $e\in G_t$ with $\opp_i(e)\in F_t$. Hence $\sum_{e\in G_t}c_A(e)=a_t(t-1)n-2V_A(t)$, and by Lemma~\ref{lem:second}(b) with $k=1$ the first sum has conditional mean $\frac1j(a_t(t-1)n-2V_A(t))+O(N^{0.6})$.

(ii) By \eqref{eq:Bcrude} and \eqref{eq:RV}, $\E[Y_A(t+1)|\past_t]=j^{-2}(a_tn(n-t)+V_A(t))+O(1)$.

(iii) In Lemma~\ref{lem:Vstar}, $\Omega'=\dett+O(N^{3.6})$. In \eqref{eq:W}, $\tr\A^3=\sum_{(x,y):xy\in F}\codeg_t(x,y)=\dett+O(N^{2.6})$, and $\tr\A^4=8S_t+2t^2N-tN$, the closed walks of length four being those around a four-cycle and the degenerate ones. By Lemma~\ref{lem:squares}, $\E|\Omega-\dett|\ind_{\Reg(t)}\le CN^{2.6}$. So $\E[V^*|\past_t]=\dett+\eps$ with $\E|\eps|\ind_{\Reg(t)}\le CN^{0.6}$.

Altogether the hypothesis of Lemma~\ref{lem:rec} holds with $\lambda_t=\frac2j-\frac1{j^2}$ and $\bar\eps=CN^{0.6}$. As for the variances, the first sum has conditional variance at most $\frac CN\sum_{e\in G_t}(c_A(e)-a_tq)^2$ by Lemma~\ref{lem:linear}, which is $O(N^2)$ in mean by Lemma~\ref{lem:cA}; $\Var(Y_A(t+1)|\past_t)=O(N)$ by Lemma~\ref{lem:varall}; and $\Var(V^*|\past_t)=O(N^{2.6})$ by Lemma~\ref{lem:Vstar}. So $\bar v=CN^{2.6}$, and $N\bar\eps+\sqrt{N\bar v}\le CN^{1.8}$.
\end{proof}

The typical value of $V_A(t)$ is of order $N^3$. The precision $N^{1.8}$, better than $N^2$, is what the central limit theorem needs.

\section{The new four-cycles at each step}\label{sec:increments}

\begin{proposition}[conditional mean]\label{prop:mean}
For $A\subset\{1,\dots,\tau\}$ there are deterministic numbers $b_A(t)$ such that, for $t\le\tau$,
\[
 \E|B_A(t)-b_A(t)|\le CN^{-0.2},\qquad
 b_A(t)=\frac{a_t}4\Bigl(1+\frac2N\Bigr)+O\Bigl(\frac{a_t(t+1)}{N^2}\Bigr)+O(N^{-0.2}).
\]
\end{proposition}
\begin{proof}
Suppose first that $\Reg(t)$ holds. For $p=\{xy,zw\}$ with $xz,yw\in M_i$, the correction in Lemma~\ref{lem:second}(b) is $2(1+q)-e_F(p)=2q-\ind_F(xw)-\ind_F(yz)$. Hence
\[
 B_A(t)=\frac{R_A(t)}{j^2}\Bigl(1+\frac{2q}j\Bigr)-\frac{U_A(t)}{j^3}+O(N^{-0.4}),
\]
where $U_A(t)$ is the sum of $\ind_F(xw)+\ind_F(yz)$ over $i\in A_t$ and over the pairs $p\subset G_t$. Equivalently,
\[
 U_A(t)=\sum_{i\in A_t}\#\bigl\{xw\in F_t\setminus M_i:\ xM_i(w)\in G_t,\ wM_i(x)\in G_t\bigr\}.
\]
Writing $\ind_{G_t}=1-\ind_{F_t}$ for the last two conditions, $U_A(t)$ is a combination of numbers of images of patterns. They have two edges of colour $i$ and one to three edges with colours at most $t$; all nonempty sets of edges have excess at least $1$, and the whole patterns have excess at most $3$. By Corollary~\ref{cor:lln}, $\E|U_A(t)-\E U_A(t)|\le CN^{2.5}$. By \eqref{eq:RV} and Proposition~\ref{prop:VA}, $R_A(t)$ is within $O(N^{1.8})$ of a deterministic number in mean. This gives the first bound, with an error $O(N^{-0.2}+N^{-0.5}+N^{-0.4})$; when $\Reg(t)$ fails we use $B_A(t)\le N^3$ and Lemma~\ref{lem:reg}.

For the value, \eqref{eq:Bcrude} holds for every history. By \eqref{eq:RV} and Proposition~\ref{prop:VA},
\[
 \E R_A(t)=a_t\Bigl(n^2-nt+\frac{t^2}4\Bigr)+O(a_t(t+1))=\frac{a_t}4(N-t)^2+O(a_t(t+1)),
\]
and $(N-t)^2/j^2=(1+1/j)^2=1+\frac2N+O(\frac{t+1}{N^2})$. Finally $|b_A(t)-\E B_A(t)|\le CN^{-0.2}$.
\end{proof}

\begin{proposition}[conditional covariance]\label{prop:cov}
Let $A,A'\subset\{1,\dots,\tau\}$ be equal or disjoint. For $t\le\tau$,
\[
 \E\Bigl|\Cov\bigl(Y_A(t+1),Y_{A'}(t+1)\bigm|\past_t\bigr)-\ind_{A=A'}\frac{a_t}4\Bigr|\le CN^{0.6}.
\]
\end{proposition}
\begin{proof}
We use \eqref{eq:LQ}. By Lemmas~\ref{lem:linear} and~\ref{lem:cA}, $\E\Var(L_A|\past_t)\le CN^{-2}N^{-1}N^3=C$. Also $|\E[Q_A|\past_t]|\le N^3\cdot CN^{-3}$. By Lemma~\ref{lem:varall} and the Cauchy--Schwarz inequality, the covariances between linear and quadratic parts are $O(\sqrt N)$ in mean. There remains $\E[Q_AQ_{A'}|\past_t]$, a sum over $(i,p)$ and $(i',p')$ with $i\in A_t$ and $i'\in A'_t$. Suppose that $\Reg(t)$ holds, since the complementary event has a negligible contribution.
\begin{itemize}
\item \emph{$p=p'$ and $i=i'$}, which requires $A=A'$. Here $\E[\cz_e^2\cz_{e'}^2|\past_t]=j^{-2}(1+O(\frac1N))$, and the sum is $j^{-2}R_A(t)(1+O(\frac1N))$. By Proposition~\ref{prop:VA}, $R_A(t)$ is $\frac{a_t}4(N-t)^2$ up to an error which is $O(N^2)$ in mean. So this part is $\frac{a_t}4+O(1)$ in mean.
\item \emph{$p=p'$ and $i\ne i'$.} The four vertices of $p$ span a four-cycle with colours $i,i'$. The mean number of four-cycles with two colours at most $t$ is $O(N^2)$, by Corollary~\ref{cor:lln}. The contribution is $O(1)$ in mean.
\item \emph{Exactly one common edge $e=xy$}, so $i\ne i'$. If $\opp_i(e)$ and $\opp_{i'}(e)$ are disjoint, two edges are isolated and occur once: $O(N^4\cdot N^{-4})$. Otherwise $M_i(x)=M_{i'}(y)$ or $M_i(y)=M_{i'}(x)$, and $i'$ is one of at most two colours: $O(N^3\cdot N^{-3})$.
\item \emph{No common vertex.} Now $\omega(4)=1.4$, and the contribution is $O(N^6\cdot N^{-5.4})=O(N^{0.6})$.
\item \emph{No common edge, but common vertices.} These are the last two cases in the proof of Lemma~\ref{lem:varall}: $O(1)$.\qedhere
\end{itemize}
\end{proof}

\begin{proposition}[fourth moment]\label{prop:fourth}
If $\Reg(t)$ holds, $\E\bigl[(Y_A(t+1)-B_A(t))^4\bigm|\past_t\bigr]\le CN^{2.6}$.
\end{proposition}
\begin{proof}
It suffices to bound the fourth moments of $L_A$ and $Q_A$, whose conditional means are $O(1)$.

$\E[Q_A^4|\past_t]$ is a sum over four elements $(i_1,p_1),\dots,(i_4,p_4)$. Join two of the indices $1,\dots,4$ if the corresponding pairs $p$ have a common vertex, and let $c$ be the number of components. We construct each component one element at a time. The first element has $O(N^3)$ choices and brings two edges. Each later element contains a vertex already present. If it brings two new edges it has $O(N^2)$ choices; if it brings one new edge, the other one is present and only $i$ is free, which gives $O(N)$ choices; if it brings none it has $O(1)$ choices. So the number of choices times $N^{-r}$, where $r$ is the number of distinct edges, is $O(N)$ for each component and $O(N^c)$ in all. If $c\ge3$, at least two components consist of one element, so at least four edges are isolated and occur once, and Lemma~\ref{lem:centred} gives the additional factor $N^{-1.4}$. The total is $O(N^{4-1.4}+N^2)$.

For $L_A$ the weights $a_t-c_A(e)$ lie in $[0,N]$, so $\E[L_A^4|\past_t]\le C\sum|\E[\cz_{e_1}\cz_{e_2}\cz_{e_3}\cz_{e_4}|\past_t]|$ over all quadruples of edges. With the same components, now for single edges, the number of choices times $N^{-r}$ is again $O(N^c)$. For $c=4$ we have $s=4$ and gain $N^{-1.4}$; for $c=3$, $s\ge2$ and we gain $N^{-1}$. The total is $O(N^{2.6}+N^2)$.
\end{proof}

\section{A central limit theorem for the first rounds}\label{sec:blocks}

\subsection{Martingales}
We use the following standard form of the central limit theorem, with a short proof.

\begin{lemma}\label{lem:clt}
For each $N$ let $\xi_1,\dots,\xi_m$ be martingale differences with respect to $(\past_s)$, with finite fourth moments, let $v_s=\E[\xi_s^2|\past_{s-1}]$ and $\Sigma_s=v_1+\dots+v_s$. If $\Sigma_m\to\sigma^2$ in probability, where $\sigma\ge0$ is a constant, and $\sum_s\E\xi_s^4\to0$, then $\xi_1+\dots+\xi_m$ converges in law to $\mathcal N(0,\sigma^2)$.
\end{lemma}
\begin{proof}
Replacing $\xi_s$ by $\xi_s\ind[\Sigma_s\le2\sigma^2+1]$ preserves the hypotheses, since $\Sigma_s$ is $\past_{s-1}$-measurable, and changes nothing with probability $1-o(1)$. So we may assume $\Sigma_m\le2\sigma^2+1$. Let $u\in\mathbb R$, $T_s=\xi_1+\dots+\xi_s$ and $\Phi_s=\exp(\mathrm iuT_s+\frac12u^2\Sigma_s)$, a bounded variable. Then
\begin{align*}
 \E[\Phi_s-\Phi_{s-1}|\past_{s-1}]&=\Phi_{s-1}\bigl(\e^{u^2v_s/2}\,\E[\e^{\mathrm iu\xi_s}|\past_{s-1}]-1\bigr),\\
 \E[\e^{\mathrm iu\xi_s}|\past_{s-1}]&=1-\tfrac12u^2v_s+O_u\bigl(\E[|\xi_s|^3|\past_{s-1}]\bigr).
\end{align*}
Let $w_s=\E[\xi_s^4|\past_{s-1}]$. By the Cauchy--Schwarz inequality $v_s^2\le w_s$ and $\E[|\xi_s|^3|\past_{s-1}]\le(v_sw_s)^{1/2}$. Hence
\[
 |\E\Phi_m-1|\le C_u\,\E\sum_s\bigl(w_s+(v_sw_s)^{1/2}\bigr)\le C_u\Bigl(\E\sum_sw_s+\Bigl(\E\sum_sv_s\Bigr)^{1/2}\Bigl(\E\sum_sw_s\Bigr)^{1/2}\Bigr)\to0.
\]
As $\exp(\frac12u^2\Sigma_m)\to\exp(\frac12u^2\sigma^2)$ in $L^1$, it follows that $\E\e^{\mathrm iuT_m}\to\e^{-u^2\sigma^2/2}$.
\end{proof}

\subsection{Blocks}
Let $l$ be fixed and let $I_1,\dots,I_l$ be consecutive intervals of colours with union $\{1,\dots,\tau'\}$, $\tau'\le\tau$, and with sizes $\ell_1,\dots,\ell_l$ such that $\ell_a/N\to x_a>0$. For $a\le b$ let
\[
 X[a,b]=\sum X_{ik}\quad\text{over the unordered pairs }\{i,k\},\ i\ne k,\ i\in I_a,\ k\in I_b .
\]

\begin{proposition}\label{prop:blocks}
Let $c[a,b]=\sum_{t+1\in I_b}b_{I_a}(t)$ for $a\le b\le l$. Under $\Qlaw$, the variables $(X[a,b]-c[a,b])/N$ converge jointly in law to independent centred Gaussian variables $Z_{ab}$ with
\[
 \Var Z_{ab}=\frac{x_ax_b}4\quad(a<b),\qquad\Var Z_{aa}=\frac{x_a^2}8 .
\]
Moreover
\begin{equation}\label{eq:centres}
\begin{aligned}
 c[a,b]&=\Bigl(1+\frac2N\Bigr)\frac{\ell_a\ell_b}4+O\Bigl(\frac{\ell_a\ell_b\tau'}{N^2}\Bigr)+o(N)\qquad(a<b),\\
 c[a,a]&=\Bigl(1+\frac2N\Bigr)\frac{\ell_a(\ell_a-1)}8+O\Bigl(\frac{\ell_a^2\tau'}{N^2}\Bigr)+o(N).
\end{aligned}
\end{equation}
\end{proposition}
\begin{proof}
We have $X[a,b]=\sum_{t+1\in I_b}Y_{I_a}(t+1)$. For real numbers $\lambda_{ab}$, $a\le b$, and for $t+1\in I_b$ put
\[
 \xi_{t+1}=\frac1N\sum_{a\le b}\lambda_{ab}\bigl(Y_{I_a}(t+1)-B_{I_a}(t)\bigr)
\]
if $\Reg(s)$ holds for all $s\le t$, and $\xi_{t+1}=0$ otherwise. These are martingale differences. By Proposition~\ref{prop:cov} the sum of the conditional variances converges in $L^1$ to
\[
 \sigma^2=\sum_{a<b}\lambda_{ab}^2\frac{x_ax_b}4+\sum_a\lambda_{aa}^2\frac{x_a^2}8 ,
\]
with an error $O(N\cdot N^{0.6}/N^2)$ from the proposition; note that $\sum_{t+1\in I_a}|I_a\cap\{1,\dots,t\}|=\ell_a(\ell_a-1)/2$. By Proposition~\ref{prop:fourth} the fourth moments add up to $O(N\cdot N^{2.6}/N^4)$. Lemma~\ref{lem:clt} gives $\sum_t\xi_{t+1}\Rightarrow\mathcal N(0,\sigma^2)$ for all $(\lambda_{ab})$, that is, the joint convergence, for the centring by $\sum_{t+1\in I_b}B_{I_a}(t)$. By Proposition~\ref{prop:mean} this random centring differs from $c[a,b]$ by $O(N\cdot N^{-0.2})$ in mean, which is $o(N)$. Finally \eqref{eq:centres} is the sum of the values in Proposition~\ref{prop:mean}.
\end{proof}

\section{The limit law}\label{sec:limit}

We prove the second assertion of Theorem~\ref{thm:clt}. Fix an integer $K\ge100/\kappa$ and cut $\{1,\dots,d\}$ into $K$ blocks $J_1,\dots,J_K$ of sizes $\lfloor d/K\rfloor$ or $\lceil d/K\rceil$. For $1\le a\le b\le K$ let $X[a,b]$ be the sum of $X_{ik}$ over the pairs of one colour of $J_a$ and one of $J_b$ (two different colours of $J_a$ if $a=b$), so that
\[
 X=\sum_{1\le a\le b\le K}X[a,b].
\]

\subsection{Few blocks}
Let $\mathcal J$ be a set of at most $\kappa K/2$ blocks. Under $\U$ the joint law of the $X[a,b]$, $a,b\in\mathcal J$, does not change if the colours are permuted so that the blocks of $\mathcal J$ come first, in any order. They then occupy colours at most $\tau$, and by Theorem~\ref{thm:input} the law of these rounds under $\U$ is within $o(1)$ of their law under $\Qlaw$. So Proposition~\ref{prop:blocks} applies to $\U$, with centres which may depend on the order chosen. But two centres $c,c'$ for the same variable $X[a,b]$, with $a<b$ or $a=b$, are such that $(X[a,b]-c)/N$ and $(X[a,b]-c')/N$ converge in law, under $\U$, to the same nondegenerate Gaussian law; so $c-c'=o(N)$. We fix the centres once and for all: $c[a,b]$ is the centre obtained when $J_a,J_b$ are the first two blocks, and $c[a,a]$ the one obtained when $J_a$ is the first block. We have shown:
\begin{equation}\label{eq:few}
\begin{minipage}{0.85\textwidth}
for every set $\mathcal J$ of at most $\kappa K/2$ blocks, the variables $(X[a,b]-c[a,b])/N$, $a\le b$ in $\mathcal J$, converge jointly under $\U$ to independent centred Gaussian variables $Z_{ab}$ with variances $\frac1{4K^2}$ if $a<b$ and $\frac1{8K^2}$ if $a=b$.
\end{minipage}
\end{equation}
In \eqref{eq:centres} we have $\tau'\le2\lceil d/K\rceil$. Summing over all pairs of blocks, the total centre is
\[
 m^{(K)}=\sum_{a\le b}c[a,b]=\frac14\Bigl(1+\frac2N\Bigr)\binom d2+O\Bigl(K^2\cdot\frac N{K^3}\Bigr)+o_K(N),
\]
and $\frac14(1+\frac2N)\binom d2=\frac{(N-1)(N^2-4)}{8N}=\frac{N(N-1)}8+O(1)$. Hence
\begin{equation}\label{eq:mK}
 m^{(K)}=\frac{N(N-1)}8+\eps_{K,N},\qquad\limsup_{N\to\infty}\frac{|\eps_{K,N}|}N\le\frac CK .
\end{equation}

\subsection{Truncated moments}
For $L>0$ let $\cut_L(x)=\max(-L,\min(L,x))$ and
\[
 \Xi_{K,L}=\sum_{1\le a\le b\le K}\cut_L\Bigl(\frac{X[a,b]-c[a,b]}N\Bigr).
\]
Let $k(K)=2\lfloor\kappa K/8\rfloor$ and $k\le k(K)$. Expand $\Xi_{K,L}^k$ into products of $k$ factors. The number of products depends only on $K$, and each product involves at most $2k\le\kappa K/2$ blocks. Since $\cut_L$ is bounded and continuous, \eqref{eq:few} gives
\begin{equation}\label{eq:moments}
 \lim_{N\to\infty}\E_\U \Xi_{K,L}^k=\E\Bigl(\sum_{1\le a\le b\le K}\cut_L(Z_{ab})\Bigr)^k\qquad(k\le k(K)),
\end{equation}
where now $(Z_{ab})_{1\le a\le b\le K}$ is a family of independent variables indexed by \emph{all} pairs. This is the step where a small number of rounds determines the whole. The sum $\Xi_{K,L}$ differs from $(X-m^{(K)})/N$ only if one of the variables is truncated, so
\begin{equation}\label{eq:trunc}
 \limsup_{N\to\infty}\U\Bigl(\frac{X-m^{(K)}}N\ne \Xi_{K,L}\Bigr)\le\sum_{a\le b}\PP(|Z_{ab}|\ge L)=:\delta(K,L),\qquad\lim_{L\to\infty}\delta(K,L)=0 .
\end{equation}

\subsection{Conclusion}
Let $\widetilde X=(X-\frac{N(N-1)}8)/N$. By \eqref{eq:mK}, \eqref{eq:moments} with $k=2$, and \eqref{eq:trunc}, the laws of $\widetilde X$ under $\U$ are tight. Let $\nu$ be the limit of a subsequence. Passing to a further subsequence, we may assume that for all integers $K\ge100/\kappa$ and $L\ge1$ the ratio $\eps_{K,N}/N$ converges to some $\eps_K$, with $|\eps_K|\le C/K$, and that $\Xi_{K,L}$ converges in law, to $\mu_{K,L}$ say. Let $\nu_K$ be the law of $x-\eps_K$ when $x$ has law $\nu$; it is the limit of the law of $(X-m^{(K)})/N$. By \eqref{eq:trunc}, $|\int f\dif\nu_K-\int f\dif\mu_{K,L}|\le2\|f\|_\infty\delta(K,L)$ for every bounded continuous $f$. So $\mu_{K,L}\to\nu_K$ weakly as $L\to\infty$, for fixed $K$.

The variables $\Xi_{K,L}$ are bounded for fixed $K,L$, so the moments of $\mu_{K,L}$ of order $k\le k(K)$ are given by \eqref{eq:moments}. As $L\to\infty$ they converge to those of $\sum_{a\le b}Z_{ab}$, a centred Gaussian variable of variance
\[
 \binom K2\frac1{4K^2}+K\cdot\frac1{8K^2}=\frac18 .
\]
Since the moment of even order $k(K)$ stays bounded, the moments of order less than $k(K)$ pass to the limit, and $\nu_K$ has the same moments as $\mathcal N(0,\frac18)$ up to this order. In particular, when $K$ is large $\nu_K$ has mean zero, so $\int x\dif\nu(x)=\eps_K$. The left side does not depend on $K$, and $\eps_K\to0$ as $K\to\infty$. So $\eps_K=0$ and $\nu_K=\nu$ for all large $K$, and all the moments of $\nu$ are those of $\mathcal N(0,\frac18)$. A Gaussian law is determined by its moments, hence $\nu=\mathcal N(0,\frac18)$. As the subsequence was arbitrary, $\widetilde X$ converges in law to $\mathcal N(0,\frac18)$.\qed

\section{The mean}\label{sec:mean}

Convergence in law does not determine $\E_\U X$. We compute it separately, with the relative entropy. Let
\[
 \alpha=\E_\U X_{12},\qquad\text{so that}\qquad\E_\U X=\binom d2\alpha .
\]
We need $\alpha$ with an error $o(1/N)$. Let $a=\lfloor\eps N\rfloor$ with $0<\eps\le\kappa$, and let $Y(t+1)=\sum_{i\le t}X_{i,t+1}$ and $B(t)=\E_\Qlaw[Y(t+1)|\past_t]$; this is the case $A=\{1,\dots,\tau\}$ of the previous sections, with $a_t=t$. Then $\sum_{t<a}\E_\U Y(t+1)=\binom a2\alpha$.

\subsection{Exponential moments for every history}

\begin{lemma}\label{lem:exp}
There are constants $\theta_0>0$ and $C$ such that for $|\theta|\le\theta_0$, $t\le\tau$ and every history
\[
 \log\E_\Qlaw\Bigl[\exp\Bigl(\frac{\theta(Y(t+1)-B(t))}N\Bigr)\Bigm|\past_t\Bigr]\le\frac{C\theta^2}N .
\]
\end{lemma}
\begin{proof}
Fix the history, let $M=M_{t+1}$ and $Y=Y(t+1)$. All expectations are conditional.

(i) \emph{$\E\e^{\theta Y/N}\le C$ for $0\le\theta\le1$.} For $e\in M$ let $h(e)=\#\{i\le t:\opp_i(e)\in M\}$. Then $Y=\frac12\sum_{e\in M}h(e)$, and since $M$ has $N/2$ edges, Jensen's inequality gives
\[
 \e^{\theta Y/N}\le\frac1n\sum_{e\in M}\e^{\theta h(e)/4}.
\]
Given $e\in M$, the rest of $M$ is uniform on the perfect matchings of $G_t-e$. The edges $\opp_i(e)$, $i\le t$, form a set of at most $t$ edges, each obtained for at most two values of $i$. Let $h'$ be the number of those which are in $M$. For $r\le t$, applying Lemma~\ref{lem:crude} $r$ times,
\[
 \E\Bigl[\binom{h'}r\Bigm|e\in M\Bigr]\le\binom tr\Bigl(\frac3N\Bigr)^r\le\frac{(3\kappa)^r}{r!} .
\]
As $h(e)\le2h'$, we get $\E[\e^{h(e)/4}|e\in M]\le C$. Sum over $e\in G_t$ with $\PP(e\in M)\le3/N$.

(ii) \emph{$\PP(Y>10N)\le10^{-\lfloor\sqrt N/10\rfloor}$.} Let $k\le\sqrt N/10$, and let $H$ be a set of at most $2k$ disjoint edges of $G_t$. Given $H\subset M$, the mean of $Y$ is at most
\[
 \frac{tN^2}4\Bigl(\frac{1.1}N\Bigr)^2+2kt\,\frac{1.1}N+4k^2\le N .
\]
The three terms bound the contributions of the pairs $\{e,\opp_i(e)\}$ with zero, one and two edges in $H$; we used Lemma~\ref{lem:crude}, and the fact that a pair belongs to at most two colours. Expanding $Y^k$ as a sum over $k$ pairs and summing over them one after the other, $\E Y^k\le N^k$. Take $k=\lfloor\sqrt N/10\rfloor$ and use Markov's inequality.

(iii) Let $\lambda=\theta/N$ and $Z=Y-B(t)$, where $0\le B(t)\le N$ by \eqref{eq:Bcrude}. From $\e^x\le1+x+\frac12x^2\e^{|x|}$ we get $\log\E\e^{\lambda Z}\le\frac12\lambda^2\E[Z^2\e^{|\lambda Z|}]$. On $\{Y\le10N\}$ we have $|\lambda Z|\le10$, and this part is at most $C\lambda^2\Var Y\le C\lambda^2N$ by Lemma~\ref{lem:varall}. On $\{Y>10N\}$ we have $|Z|\le Y\le N^2$, and by the Cauchy--Schwarz inequality this part is at most $\lambda^2N^4(\E\e^{2\theta_0Y/N})^{1/2}\PP(Y>10N)^{1/2}\le\lambda^2$ for $N$ large, by (i) and (ii), if $\theta_0\le\frac12$.
\end{proof}

\subsection{Change of law}
For a function $f$ of the round $t+1$ and of the past, and $\lambda>0$, the variational formula for the relative entropy gives
\[
 \lambda\,\E_\U[f|\past_t]\le\KL_t+\log\E_\Qlaw[\e^{\lambda f}|\past_t],
\]
where $\KL_t$ is the relative entropy of the conditional law of $M_{t+1}$ under $\U$ with respect to the one under $\Qlaw$. By the chain rule, $\sum_{t<a}\E_\U\KL_t$ is the relative entropy of the first $a$ rounds, at most $\Ent$. We take $f=\pm(Y(t+1)-B(t))$ and $\lambda=\theta/N$ with $0<\theta\le\theta_0$. By Lemma~\ref{lem:exp},
\begin{equation}\label{eq:change}
 \Bigl|\sum_{t<a}\E_\U\bigl[Y(t+1)-B(t)\bigr]\Bigr|\le\frac{N\Ent}\theta+Ca\theta .
\end{equation}

\subsection{The mean of \texorpdfstring{$B(t)$}{B(t)} under the uniform law}
Here exchangeability gives an exact formula. For $i\le t$, consider the pairs $\{e,\opp_i(e)\}\subset F_t\setminus M_i$. Those of one colour $k$ are the four-cycles of $M_i\cup M_k$, and their mean number is $\alpha$ for each $k$. For two different colours $k,l$ the mean number of pairs with these colours is a number $\beta$ which does not depend on $i,k,l$. So
\[
 \E_\U V_i(t)=(t-1)\alpha+\binom{t-1}2\beta,\qquad n(n-1)=(d-1)\alpha+\binom{d-1}2\beta,
\]
where the second equation counts all pairs $\{e,\opp_i(e)\}$. We eliminate $\beta$ and use $\frac{n(n-1)}{(d-1)(d-2)}=\frac14+O(\frac1N)$:
\[
 \E_\U V_i(t)=\frac{t^2}4+O\bigl((1+\alpha)(t+1)\bigr).
\]
Now \eqref{eq:Bcrude} holds for every history. With \eqref{eq:RV}, and the same computation as at the end of the proof of Proposition~\ref{prop:mean},
\[
 \E_\U B(t)=\frac t4\Bigl(1+\frac2N\Bigr)+O\Bigl((1+\alpha)\frac{(t+1)^2}{N^2}\Bigr).
\]

\subsection{Conclusion}
Summing over $t<a$ and using \eqref{eq:change},
\[
 \binom a2\alpha=\binom a2\,\frac14\Bigl(1+\frac2N\Bigr)+O\Bigl((1+\alpha)\frac{a^3}{N^2}+\frac{N\Ent}\theta+a\theta\Bigr).
\]
Since $a^3/N^2$ is much smaller than $a^2$, this shows first that $\alpha=O(1)$, and then that
\[
 \alpha=\frac14\Bigl(1+\frac2N\Bigr)+\frac1N\,O\Bigl(\eps+\frac{\Ent}{\theta\eps^2}+\frac\theta\eps\Bigr).
\]
Take $\theta=\eps^2$ with $\eps$ small, let $N\to\infty$, so that $\Ent\to0$ by Theorem~\ref{thm:input}, and then let $\eps\to0$. We obtain $\alpha=\frac14(1+\frac2N)+o(\frac1N)$, and
\[
 \E_\U X=\binom d2\alpha=\frac{(N-1)(N^2-4)}{8N}+o(N)=\frac{N(N-1)}8+o(N).
\]
This completes the proof of Theorem~\ref{thm:clt}.\qed

\begin{remark}
The value $\frac14(1+\frac2N)$ is, up to $O(N^{-2})$, the mean number of four-cycles in the union of two uniformly random disjoint perfect matchings. So the means of $X_{12}$ under $\U$ and under $\Qlaw$ differ by $o(1/N)$, although Theorem~\ref{thm:input} gives no rate.
\end{remark}

\section{Patterns, subsystems, two rounds and the maximum}\label{sec:patterns}

The proofs of this section use exchangeability in the same way, and moments under $\Qlaw$. We cut the colours into a fixed number $K$ of blocks as in Section~\ref{sec:limit}. If $l$ is fixed and $l\lceil d/K\rceil\le\tau$, an event or a variable which depends only on the rounds of $l$ given blocks has the same law under $\U$ as if these blocks came first, and then Theorem~\ref{thm:input} allows us to compute it under $\Qlaw$ up to $o(1)$ in total variation.

\subsection{Proof of Theorem~\ref{thm:patterns}}
Let $P$ have $v$ vertices, $c$ colours and $e$ edges. We fix $K$ with $c\lceil d/K\rceil\le\tau$; in (c), $K$ will be arbitrarily large. The \emph{type} of a copy of $P$ tells which block contains each colour, up to the automorphisms of $P$. There are finitely many types $T$, a number depending on $P$ and $K$, and $X_P=\sum_TX_{P,T}$, where $X_{P,T}$ is the number of copies of type $T$. Each $X_{P,T}$ depends on at most $c$ blocks.

(a) Let $\ex(E')<0$. A copy of $P$ contains a copy of the pattern formed by $E'$. Under $\Qlaw$ the mean number of copies of this pattern with colours in given first blocks is $O(N^{\ex(E')})=o(1)$ by Corollary~\ref{cor:lln}. So under $\U$ there is no such copy in a given set of $c$ blocks with probability $1-o(1)$. Take a union bound over the sets of $c$ blocks.

(b) By Corollary~\ref{cor:lln}, placing the blocks of $T$ first, $X_{P,T}/\E_\Qlaw X_{P,T}\to1$ in probability under $\Qlaw$, hence under $\U$. The deterministic numbers $\E_\Qlaw X_{P,T}$ add up, over the types, to $(1+o(1))N^vd^cN^{-e}/\aut(P)$. So $X_P$ is $(1+o(1))N^{\ex(P)}/\aut(P)$ with probability $1-o(1)$.

(c) Let $\mathcal T$ be a finite set of types which involve only a set of blocks of total size at most $\tau$, placed first. We claim that under $\Qlaw$ the $X_{P,T}$, $T\in\mathcal T$, converge jointly to independent Poisson variables with means $\lambda_T=\lim\E_\Qlaw X_{P,T}$. It suffices to show that the joint factorial moments converge to $\prod\lambda_T^{r_T}$. Such a moment is a sum over the lists of $r=\sum r_T$ distinct copies. The lists of copies without common vertices or colours give $\prod\lambda_T^{r_T}+o(1)$, by Lemma~\ref{lem:conf}. We show that the other lists contribute $O(1/N)$. A list in which an edge receives two colours, or in which two different edges with a common vertex have the same colour, never occurs, and we discard it. Add the copies one at a time and follow the exponent of $N$ in the number of choices times the probability. If a new copy has the set $E'$ of coloured edges in common with the previous ones, with $E'$ neither empty nor equal to the set of all edges of the copy, the exponent decreases by at least $\ex(E')\ge1$, because $\ex(P)=0$. If the new copy has only vertices or colours in common with the previous ones, it decreases by at least $1$. If all its edges are present already, the exponent does not change; but then, the copies being distinct, these edges come from at least two previous copies, which divide the set of edges into nonempty parts $E_1,\dots,E_h$, $h\ge2$. If these previous copies had pairwise no common vertex and no common colour, the excess would be additive and $0=\ex(P)=\sum\ex(E_i)>0$. So two of them meet, and the exponent has decreased before. As it never increases, the claim follows.

By Theorem~\ref{thm:input} and exchangeability the same joint convergence holds under $\U$ for every set $\mathcal T$ of types which involve at most $\frac12\kappa K$ blocks. We conclude as in Section~\ref{sec:limit}. Let $\Xi=\sum_T\min(X_{P,T},L)$, over all types. A moment of order $k$ of $\Xi$ involves at most $kc$ blocks at a time, so for $kc\le\frac12\kappa K$ it converges to the moment of $\sum_T\min(\Pi_T,L)$, where the $\Pi_T$ are independent Poisson variables of means $\lambda_T$. The probability that $\Xi\ne X_P$ is at most $\sum_T\PP(\Pi_T>L)+o(1)$. As $L\to\infty$, every limit in law of $X_P$ has the same moments of order less than $\lfloor\kappa K/(2c)\rfloor-1$ as $\sum_T\Pi_T$, a Poisson variable of mean $\sum_T\lambda_T=1/\aut(P)$. This holds for arbitrarily large $K$, and a Poisson law is determined by its moments.\qed

\subsection{Proof of Theorem~\ref{thm:sub}}
A sub-one-factorization of order $4$ is a copy of the pattern $K_4$ with its one-factorization. This pattern has $4$ vertices, $3$ colours, $6$ edges and $24$ automorphisms; its excess is $1$, and every proper nonempty set of edges has excess at least $2$. So Theorem~\ref{thm:patterns}(b) gives the number $(1+o(1))N/24$.

Let now $W$ be a sub-one-factorization of order $m$ with $6\le m<N$; the order is even. Its $m-1$ colours map $W$ to itself. As $m-1<d$ there is another colour, whose edges join $W$ to its complement, so $m\le N/2$. We only retain the following: there are five different colours $s_1,\dots,s_5$ and a set $W$ of even size, $6\le|W|\le N/2$, which is mapped to itself by each of the rounds $M_{s_1},\dots,M_{s_5}$, regarded as involutions. Call this a \emph{closed set}. Take $K=\lceil10/\kappa\rceil$ blocks. The five colours lie in at most five blocks, and there are $\binom K5$ sets of five blocks. So it suffices to show that under $\Qlaw$ there is no closed set with colours at most $\tau$, with probability $1-o(1)$.

Fix $W$ with $|W|=2h$ and a colour $s\le\tau$. Given the previous rounds, we apply Lemma~\ref{lem:crude} $h$ times, with $\nu\le\kappa N$ and at least $N/2$ remaining vertices. There are at most $(2h-1)!!$ perfect matchings of $W$, so the probability that $M_s$ maps $W$ to itself is at most
\[
 (2h-1)!!\prod_{i=0}^{h-1}\frac1{N-2i-2-2\kappa N}\le(1-6\kappa)^{-h}\prod_{i=1}^h\frac{2i-1}{N-2i+1}\le(1-6\kappa)^{-h}\binom nh^{-1}.
\]
Here we used $N-2i-2-2\kappa N\ge(1-6\kappa)(N-2i)$ and $\frac{2i-1}{N-2i+1}\le\frac{i}{n-i+1}$. The number of sets $W$ is $\binom{2n}{2h}\le(2h+1)\binom nh^2$, by Vandermonde's identity. Treating the five colours in their order, the mean number of closed sets with five given colours, summed over the choices of the colours, is at most
\[
 N^5\sum_{h=3}^{\lfloor n/2\rfloor}(2h+1)(1-6\kappa)^{-5h}\binom nh^{-3}.
\]
The term $h=3$ is $O(N^{5-9})$. For $4\le h\le n/2$ we have $\binom nh\ge\binom n4$ and $\binom nh\ge2^h$, so $\binom nh^{-3}\le\binom n4^{-5/2}2^{-h/2}$, and if $\kappa$ is small enough these terms add up to $O(N^{5-10})$. The mean is $O(N^{-4})$.\qed

\subsection{Proof of Theorem~\ref{thm:two}}
(a) Under $\Qlaw$ the pair $(M_1,M_2)$ consists of two uniform perfect matchings conditioned to be disjoint: $M_1$ is uniform, and $M_2$ is uniform among the perfect matchings disjoint from $M_1$, whose number does not depend on $M_1$. By exchangeability the law of $(M_i,M_k)$ under $\U$ is that of $(M_1,M_2)$. Apply Theorem~\ref{thm:input}.

(b) It suffices to consider $\Qlaw$ and the rounds $1$ and $2$. The cycles of length $2l$ of $K_N$ with a proper colouring by the colours $1,2$ number $\frac{N^{2l}}{2l}(1+O(\frac1N))$, and different cycles of $M_1\cup M_2$ have no common vertex. By Lemma~\ref{lem:conf} the joint factorial moments of the numbers of cycles of lengths $4,\dots,2L$ converge to those of independent Poisson variables with means $\frac1{2l}$, $2\le l\le L$.

(c) Let $M,M'$ be independent uniform perfect matchings. Follow the cycle of $M\cup M'$ which contains a given vertex, by revealing the partners under $M'$ one at a time, and start again from a new vertex each time a cycle closes. When $2k$ vertices have no revealed partner, the partner of the current end is uniform among $2k-1$ vertices, and exactly one of them closes the cycle. So the number of cycles, where a common edge counts as a cycle, is a sum of independent Bernoulli variables of parameters $\frac1{2k-1}$, $1\le k\le n$. Its mean is $\frac12\log N+O(1)$ and its variance is smaller than its mean, so it is $(\frac12+o(1))\log N$ with probability $1-o(1)$ by Chebyshev's inequality. The probability that $M$ and $M'$ are disjoint is bounded below: the number of common edges converges to $\Poi(\frac12)$, by its factorial moments. So the same estimate holds conditionally on this event, and by (a) for $(M_i,M_k)$.\qed

\subsection{Proof of Theorem~\ref{thm:max}}
Let $p_r=\PP(\Poi(\frac14)\ge r)$. We first work under $\Qlaw$ with colours at most $\tau$.

\emph{One pair.} Let $i\ne k$. A four-cycle with colours $i,k$ is given by $(x,y,z,w)$ with $xy,zw\in M_i$ and $yz,wx\in M_k$, and by four such quadruples. So there are $\frac1{s!}(\frac{N^4}4)^s(1+O(\frac{s^2}N))$ possible sets of $s$ such cycles without common vertices, with $4s$ edges each. By Lemma~\ref{lem:conf},
\begin{equation}\label{eq:binmom}
 \E_\Qlaw\binom{X_{ik}}s=\frac{4^{-s}}{s!}\Bigl(1+O\Bigl(\frac{\log^2N}N\Bigr)\Bigr)\qquad\text{uniformly for }s\le C\log N .
\end{equation}
We use the inclusion--exclusion formula
\[
 \ind[X\ge r]=\sum_{s\ge r}(-1)^{s-r}\binom{s-1}{r-1}\binom Xs ,
\]
whose partial sums are alternately upper and lower bounds. By \eqref{eq:binmom} the mean of the term $s=r+u$ is at most $\frac{4^{-r}}{r!}\cdot\frac{4^{-u}}{u!}(1+o(1))$. Truncating at $u=u_N\to\infty$ slowly, we get $\Qlaw(X_{ik}\ge r)=(1+o(1))p_r$ uniformly for $1\le r\le3\log N/\log\log N$.

\emph{Two pairs.} Let $\{i,k\}\ne\{i',k'\}$, possibly with a common colour. Then $\Qlaw(X_{ik}\ge r,\,X_{i'k'}\ge r)\le(1+o(1))p_r^2$, uniformly in the same range. Indeed the product of the two indicators is at most $U(X_{ik})U(X_{i'k'})$, where $U$ is a truncated sum which is an upper bound, and it suffices that $\E\binom{X_{ik}}s\binom{X_{i'k'}}{s'}$ be the product of the means up to a factor $1+O(\log^2N/N)$. The left side is a sum over two sets, of $s$ cycles with colours $i,k$ and of $s'$ cycles with colours $i',k'$. For the sets without common vertices the claim follows from Lemma~\ref{lem:conf}. We bound the contribution of the others, relative to the product of the means.
\begin{itemize}
\item \emph{No common colour.} If the two sets have $u\ge1$ common vertices, the number of choices is multiplied by at most $(C\log^2N/N)^u$. An edge which belongs to both sets would have two colours, so either the configuration does not occur, or all its edges are different and its probability is unchanged. The sum over $u\ge1$ is $O(\log^2N/N)$.
\item \emph{One common colour,} say $i=i'$ and $k\ne k'$. At a common vertex there is an edge of colour $i$ in each set. If these edges are different the configuration does not occur. So the common vertices are the ends of $u\ge1$ common edges of colour $i$. The number of choices is multiplied by at most $(C\log^2N/N^2)^u$ and the probability by $O(N^u)$. The sum over $u\ge1$ is again $O(\log^2N/N)$.
\end{itemize}

\emph{Conclusion.} Consider the pairs $\{i,k\}$ with one colour in each of two given blocks, or both in one block, placed first. Their number is $\Theta(N^2)$. If $\mu_r\to0$, none of them has $X_{ik}\ge r$, with probability $1-o(1)$ under $\Qlaw$, hence under $\U$. If $\mu_r\to\infty$, the number of those with $X_{ik}\ge r$ has a mean tending to infinity, and a second moment at most $1+o(1)$ times the square of its mean; so it is positive with probability $1-o(1)$. By a union bound over the $\binom{K+1}2$ choices of the blocks for the first case, and with one choice for the second, $\max_{i<k}X_{ik}<r$ with probability $1-o(1)$ if $\mu_r\to0$, and $\max_{i<k}X_{ik}\ge r$ with probability $1-o(1)$ if $\mu_r\to\infty$.

Since $p_{r+1}/p_r\sim\frac1{4r}$ as $r\to\infty$ and $\log p_r=-(1+o(1))r\log r$, we have $\rho_N\sim2\log N/\log\log N$. By definition $\mu_{\rho_N-1}>\sqrt{\log N}\to\infty$, and $\mu_{\rho_N+1}\le C\sqrt{\log N}/\rho_N\to0$. So the maximum is $\rho_N-1$ or $\rho_N$.\qed

\section{Unions of a fixed number of rounds}\label{sec:unions}

We prove Theorems~\ref{thm:unions} and~\ref{thm:deficit}. The integer $r\ge3$ is fixed, and constants may depend on it. In this section $D$ always denotes a set of $r$ colours. Let $\kappa_r\in(0,\kappa]$ be a small constant, which depends only on $r$, and $\tau_r=\lfloor\kappa_rN\rfloor$. For a set $S$ of vertices let $\partial_DS$ be the set of the edges of $G_D$ between $S$ and its complement. Finally $I(x)=-x\log x-(1-x)\log(1-x)$ for $0<x<1$, and $I(0)=0$.

\subsection{All sets of colours at the same time}
Cut the colours into $K=\lceil2r/\kappa_r\rceil$ blocks of at most $\lceil d/K\rceil$ colours. Every set $D$ lies in the union of $r$ blocks, which contains at most $\tau_r$ colours. Let $\mathcal B$ be a property of $D$ which depends only on $G_D$. By exchangeability and Theorem~\ref{thm:input}, as in Section~\ref{sec:patterns},
\begin{equation}\label{eq:alld}
 \U(\text{some $D$ has }\mathcal B)\le\binom Kr\bigl(\Qlaw(\text{some }D\subset\{1,\dots,\tau_r\}\text{ has }\mathcal B)+o(1)\bigr).
\end{equation}
The number $K$ does not depend on $N$. So it is enough to consider $\Qlaw$ and the first $\tau_r$ rounds. There are at most $N^r$ sets $D$ of these colours, and a union bound over them is possible.

\subsection{Edge expansion}

\begin{lemma}\label{lem:leave}
Let $S$ be a set of $s\le N/2$ vertices, let $0\le k\le s$ be of the parity of $s$, and $h=\frac{s-k}2$. For every history of $t<\tau_r$ rounds, the conditional probability under $\Qlaw$ that $M_{t+1}$ has exactly $k$ edges between $S$ and its complement is at most $\binom sk(1-6\kappa_r)^{-h}\binom nh^{-1}$.
\end{lemma}
\begin{proof}
Choose the $k$ vertices of $S$ whose partners are outside $S$. The $2h$ other vertices of $S$ form a set which $M_{t+1}$ maps to itself. The probability of this was bounded by $(1-6\kappa)^{-h}\binom nh^{-1}$ in the proof of Theorem~\ref{thm:sub}, for colours at most $\kappa N$; use the same bound with $\kappa_r$ in place of $\kappa$.
\end{proof}

\begin{proposition}\label{prop:edges}
Let $\delta=\frac1{8(3r+2)}$, and let $\kappa_r$ be small enough. Under $\Qlaw$, with probability $1-o(1)$, every $D\subset\{1,\dots,\tau_r\}$ satisfies
\begin{equation}\label{eq:edgeexp}
 |\partial_DS|\ge\delta|S|\qquad\text{for all sets $S$ of vertices with }1\le|S|\le N/2,
\end{equation}
except, if $r=3$, those for which $G_D$ has a connected component with $4$ or $6$ vertices.
\end{proposition}
\begin{proof}
Let $D$ and $S$ violate \eqref{eq:edgeexp}, let $s=|S|$, and let $k_1,\dots,k_r$ be the numbers of edges of the $r$ colours in $\partial_DS$, so that $k=\sum k_i<\delta s$. If $s\le r$, every vertex of $S$ has a neighbour in $G_D$ outside $S$ and $k\ge s$. So $s\ge r+1$. Lemma~\ref{lem:leave} holds for every history, so the bounds for the $r$ colours may be multiplied.

\emph{No edge leaves $S$.} Then $s=2h$ is even. Since $\binom{2n}{2h}\le(2h+1)\binom nh^2$, the mean number of pairs $(D,S)$ is at most
\begin{equation}\label{eq:closedr}
 N^r\sum_h(2h+1)(1-6\kappa_r)^{-rh}\binom nh^{-(r-2)}.
\end{equation}
If $r\ge4$, then $s\ge r+1$ and the parity give $h\ge3$. The term $h=3$ is $O(N^{r-3(r-2)})=O(N^{-2})$. For $4\le h\le n/2$ both $\binom n4$ and $2^h$ are lower bounds for $\binom nh$. Write $r-2=a+b$ with $a=\frac{r+1}4$ and $b=\frac{3r-9}4>0$. If $(1-6\kappa_r)^{-r}<2^{b}$, these terms add up to $O(N^{r-4a})=O(N^{-1})$. If $r=3$ the terms $h=2$ and $h=3$ correspond to the exceptions, because the vertex set of a component with $4$ or $6$ vertices is such a set $S$, and conversely a set $S$ of $4$ or $6$ vertices which no edge leaves is the vertex set of one component. For $h\ge4$ we use $\binom nh\ge\binom n4^{7/8}2^{h/8}$ and obtain $O(N^{-1/2})$.

\emph{Some edge leaves $S$.} Then $1\le k<\delta s$, so $s>1/\delta$. Let $x=s/N\le\frac12$. We have $\binom Ns\le\e^{NI(x)}$ and $\binom n{h_i}\ge\frac1{n+1}\e^{nI(h_i/n)}$, where $h_i=\frac{s-k_i}2$ and $\frac{h_i}n=\frac{s-k_i}N\ge(1-\delta)x$. As $I$ is increasing on $[0,\frac12]$, concave, and $I(0)=0$, we get $I(h_i/n)\ge(1-\delta)I(x)$. Moreover $\prod_i\binom s{k_i}\le\binom{rs}k\le\e^{rsI(\delta/r)}$, and there are at most $(s+1)^r$ sequences $(k_i)$. So for given $s$ the mean number of pairs $(D,S)$ is at most $\e^{E(s)}$ with
\[
 E(s)=NI(x)\Bigl(1-\frac r2(1-\delta)\Bigr)+s\Bigl(rI\bigl(\tfrac\delta r\bigr)+\frac r2\log\frac1{1-6\kappa_r}\Bigr)+3r\log N .
\]
The first bracket is at most $-0.48$. As $rI(\delta/r)\le\delta(1+\log\frac r\delta)$ decreases with $r$ and is less than $0.075$ for $r=3$, the second bracket is at most $\frac18\log2$ if $\kappa_r$ is small. Since $NI(x)\ge s\log\frac Ns\ge s\log2$, it follows that $E(s)\le-\frac14NI(x)+3r\log N$. If $s\le\sqrt N$, then $NI(x)\ge\frac s2\log N\ge\frac1{2\delta}\log N$ and $E(s)\le(3r-\frac1{8\delta})\log N=-2\log N$. If $s>\sqrt N$, then $E(s)\le-\frac{\log2}4\sqrt N+3r\log N$. The sum of $\e^{E(s)}$ over $s$ tends to zero.
\end{proof}

\subsection{Distance from bipartite graphs}

\begin{proposition}\label{prop:bip}
Let $\rho=4\kappa_r$, with $\kappa_r$ small enough. Under $\Qlaw$, with probability $1-o(1)$, the following holds for all $D\subset\{1,\dots,\tau_r\}$ and all disjoint sets $B,C$ of vertices with $|B\cup C|\ge(1-\rho)N$: there are at least $\rho N$ pairs $(x,i)$ with $x\in B\cup C$ and $i\in D$ such that $M_i(x)$ is not in the other one of the two sets.
\end{proposition}
\begin{proof}
Otherwise each $M_i$, $i\in D$, has at least $\frac12(N-2\rho N)$ edges between $B$ and $C$, hence contains a set of $h=\lfloor(\frac12-\rho)N\rfloor$ such edges. In particular $|B|,|C|\ge h$, and so $|B|,|C|\le(\frac12+\rho)N+1$. Below, $o_\kappa(1)$ is a quantity which is arbitrarily small if $\kappa_r$ is small and then $N$ is large. There are at most $\binom{|B|}h\binom{|C|}hh!=\e^{o_\kappa(1)N}h!$ sets of $h$ disjoint edges between $B$ and $C$. By Lemma~\ref{lem:crude}, applied $h$ times, a round contains a given one of them with conditional probability at most $\prod_{u<h}(N-2u-2-2\kappa_rN)^{-1}$. For $u<h$ we have $N-2u\ge2\rho N=8\kappa_rN$, so replacing the factors by $(N-2u)^{-1}$ costs at most
\[
 \exp\Bigl(\sum_{u<h}\frac{6\kappa_rN}{N-2u}\Bigr)=\e^{o_\kappa(1)N}.
\]
Since $\prod_{u<h}(N-2u)=2^h\frac{n!}{(n-h)!}$ and $h!\,(n-h)!\le n!$, a round has the required property for given $B,C$ with conditional probability at most $2^{-h}\e^{o_\kappa(1)N}=2^{-N/2}\e^{o_\kappa(1)N}$. There are at most $2^N\e^{o_\kappa(1)N}$ pairs $(B,C)$ and $N^r$ sets $D$. So the mean number of exceptions is at most $N^r2^{N(1-r/2)}\e^{o_\kappa(1)N}$, which tends to zero because $r\ge3$.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:unions}(a)}
Let $D$ satisfy \eqref{eq:edgeexp} and the conclusion of Proposition~\ref{prop:bip}. Consider the bipartite double cover $\widetilde G$ of $G_D$: its vertices are $(x,0)$ and $(x,1)$ for all vertices $x$ of $K_N$, and $(x,0)$ is joined to $(y,1)$ if $xy\in G_D$. It is $r$-regular with $2N$ vertices, and its eigenvalues are the numbers $\pm\lambda_l(G_D)$, $1\le l\le N$. So its second largest eigenvalue is $\max(\lambda_2(G_D),-\lambda_N(G_D))$. We bound its edge expansion.

A set of vertices of $\widetilde G$ is of the form $L\times\{0\}\cup R\times\{1\}$. Let $1\le m=|L|+|R|\le N$. The number of edges which leave this set is
\[
 b=\#\{(x,i):x\in L,\ M_i(x)\notin R\}+\#\{(x,i):x\in R,\ M_i(x)\notin L\},
\]
where $i$ runs over $D$. Let $A=L\cap R$, $B=L\setminus R$, $C=R\setminus L$ and $Y=B\cup C$, so that $m=2|A|+|Y|$.
\begin{itemize}
\item If $x\in A$ and $M_i(x)\notin A$, then $(x,i)$ is counted in $b$. So $b\ge|\partial_DA|\ge\delta|A|$, since $|A|\le N/2$.
\item Let $\beta$ be the number of pairs $(x,i)$ with $x\in Y$ such that $M_i(x)$ is not in the other one of the sets $B,C$. Then $\beta\le b$. Indeed let $x\in B$ and $y=M_i(x)\notin C$. If $y\notin R$, then $(x,i)$ is counted in the first term of $b$. Otherwise $y\in A$ and $M_i(y)=x\notin R$, so $(y,i)$ is counted in the first term. For $x\in C$ use the second term in the same way. Different pairs $(x,i)$ lead to different contributions. In particular $|\partial_DY|\le\beta\le b$.
\end{itemize}
If $|Y|\le N/2$, then $b\ge\delta\max(|A|,|Y|)\ge\frac\delta3m$. If $|Y|>N/2$ and $N-|Y|\ge\rho N$, then $b\ge|\partial_DY|\ge\delta(N-|Y|)\ge\delta\rho m$. If $|Y|\ge(1-\rho)N$, then $b\ge\beta\ge\rho N\ge\rho m$. In all cases $b\ge\delta\rho m$, as $\rho<\frac13$. By the discrete Cheeger inequality \cite[Theorem~2.4]{HLW}, the second eigenvalue of $\widetilde G$ is at most $r-\eps_r$ with $\eps_r=\frac{(\delta\rho)^2}{2r}$. For $r\ge4$, Propositions~\ref{prop:edges} and~\ref{prop:bip} and \eqref{eq:alld} complete the proof.\qed

\subsection{Dense patterns}
Let $F$ be a finite connected graph with minimum degree at least $2$ which is not a cycle. Its \emph{non-backtracking operator} acts on functions of the oriented edges by $(\mathsf B\varphi)(x\to y)=\sum\varphi(y\to z)$, where the sum is over the neighbours $z\ne x$ of $y$. It is irreducible. Let $\mu(F)$ be its spectral radius.

\begin{lemma}\label{lem:tangle}
Let $F$ be as above, of maximum degree at most $r$, with $\mu=\mu(F)>\sqrt{r-1}$. If an $r$-regular graph $G$ with $N$ vertices contains $F$, then $\lambda_2(G)\ge\mu+\frac{r-1}\mu-o(1)$, where $o(1)$ depends only on $F$, $r$ and $N$.
\end{lemma}
This is essentially contained in Theorems~3.13 and~4.2 of Friedman \cite{Fri}, who calls such subgraphs tangles. We include a proof.
\begin{proof}
Let $\varphi>0$ satisfy $\mathsf B\varphi=\mu\varphi$, and let $g(x)=\sum_y\varphi(x\to y)$, over the neighbours of $x$ in $F$. Then $g(y)=\mu\varphi(x\to y)+\varphi(y\to x)$ for every oriented edge. Exchanging $x$ and $y$ gives $\varphi(y\to x)=\frac1\mu(g(x)-\varphi(x\to y))$. Summing the first identity over the neighbours $y$ of $x$, we find
\[
 \sum_yg(y)=\mu g(x)+\frac{\deg_F(x)-1}\mu\,g(x).
\]
Let $T$ be the $r$-regular graph obtained from $F$ by attaching $r-\deg_F(x)$ infinite trees at each vertex $x$. Put $g(z)=g(x)\mu^{-l}$ if $z$ is at distance $l$ from $F$ in a tree attached at $x$. By the last identity, $g$ is an eigenfunction of the adjacency operator of $T$ with eigenvalue $\lambda=\mu+\frac{r-1}\mu$. It is square integrable because $r-1<\mu^2$.

There is a covering map $\pi$ from $T$ to the component of $G$ which contains $F$. Let $g_l$ be the restriction of $g$ to the vertices at distance at most $l$ from $F$, and $f(v)=\bigl(\sum_{\pi(z)=v}g_l(z)^2\bigr)^{1/2}$. Then $\|f\|=\|g_l\|$. If $vw$ is an edge of $G$, the edges of $T$ above it match the vertices above $v$ with those above $w$. So by the Cauchy--Schwarz inequality the quadratic form of $G$ at $f$ is at least that of $T$ at $g_l$, which is $(\lambda-o(1))\|g_l\|^2$ as $l\to\infty$. For fixed $l$ the support of $f$ has a bounded number of vertices, so the projection of $f$ to the constant functions has norm $O(N^{-1/2})\|f\|$. Therefore $\lambda_2(G)\ge\lambda-o(1)$: let first $N\to\infty$, then $l\to\infty$.
\end{proof}

By the inequality of the means $\mu+\frac{r-1}\mu>2\sqrt{r-1}$ for $\mu\ne\sqrt{r-1}$. For the complete graph, $\mu(K_m)=m-2$.

\begin{lemma}\label{lem:dense}
\begin{enumerate}
\item[(a)] Let $m\ge4$ and $\binom{m-1}2\le c\le\binom m2$. The graph $K_m$ has a proper colouring with $c$ colours for which $\ex(E')\ge1$ for every nonempty set $E'$ of edges.
\item[(b)] For every $r\ge3$ there is a pattern $F$ with at most $r$ colours, of maximum degree at most $r$, such that $\ex(E')\ge1$ for every nonempty set $E'$ of edges and $\mu(F)>\sqrt{r-1}$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) All colour classes will have one or two edges; we call the classes of two edges \emph{pairs}. If $E'$ has vertex set $T$ and $c'$ colours, then $|E'|-c'$ is at most the number of pairs contained in $T$. So it suffices that
\begin{equation}\label{eq:pairs}
 \text{every nonempty set $T$ of vertices contains at most $|T|-1$ pairs.}
\end{equation}
This property is preserved if some pairs are replaced by single edges of different colours, so it suffices to find $m-1=\binom m2-\binom{m-1}2$ pairs. For $m=4$ take the three pairs of $K_4$. For $m=5$ take four of the five classes of the proper colouring of $K_5$ with five colours. The class number $v$ misses only the vertex $v$, so a set of four vertices contains at most one pair. For $m\ge6$ start from the pairs in $K_{m-1}$. They use $2(m-2)<\binom{m-1}2$ edges, so there is an edge $f$ in no pair; add a pair formed by $f$ and an edge $ma$ with $a\notin f$. To check \eqref{eq:pairs}, map each of the added pairs contained in $T$ to its largest vertex, which is at least $6$. This map is injective. The other pairs in $T$ are at most $|T\cap\{1,\dots,5\}|-1$ if this set is not empty. If it is empty, the smallest vertex of $T$ is not the largest vertex of a pair contained in $T$.

(b) If $\binom{m-1}2\le r\le(m-2)^2$ and $m\ge4$, take $K_m$ with $c=\min(r,\binom m2)$ colours as in (a); its degree $m-1$ is at most $r$. If $r<(m-2)^2+1$ then $m-2>\sqrt{r-1}$. The intervals are $[3,4]$, $[6,9]$, $[10,16]$, $[15,25]$ and so on. From $m=5$ on they leave no gap, because $(m-2)^2+1-\binom m2=\frac12(m-2)(m-5)\ge0$. There remains $r=5$. Take the proper colouring of $K_5$ with five colours and remove an edge; \eqref{eq:pairs} holds as before. This graph is connected with minimum degree $3$ and contains $K_4$ as a proper subgraph, so $\mu(F)>\mu(K_4)=2$ by the Perron--Frobenius theorem.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:unions}(b) and (c)}\label{ss:unionsbc}
(b) Let first $r\ge4$, let $F$ be as in Lemma~\ref{lem:dense}(b), and $2\eta_r=\mu(F)+\frac{r-1}{\mu(F)}-2\sqrt{r-1}>0$. By Theorem~\ref{thm:patterns}(b) there is a copy of $F$ in $\Fac$ with probability $1-o(1)$. For a set $D$ which contains its colours, $G_D$ contains $F$ and $\lambda_2(G_D)\ge2\sqrt{r-1}+\eta_r$ for $N$ large, by Lemma~\ref{lem:tangle}. By (a) all the graphs $G_D$ are connected.

Let now $r=3$. If $F=K_4$, then $F$ is a component of $G_D$. We use instead $F=K_4^-$, the graph $K_4$ without an edge, with the colouring induced by the one of $K_4$ with three colours. It has $4$ vertices, $5$ edges and $3$ colours, and all nonempty sets of its edges have excess at least $2$. It consists of three paths of lengths $1,2,2$ between two vertices, and $\mu=\mu(K_4^-)$ satisfies
\[
 \frac1{\mu+1}+\frac2{\mu^2+1}=1,\qquad\text{that is,}\qquad\mu^3=\mu+2 .
\]
So $\mu\approx1.5214>\sqrt2$, and $\mu+\frac2\mu\approx2.8360>2\sqrt2\approx2.8284$. We work under $\Qlaw$ with colours at most $\tau_3$. By Corollary~\ref{cor:lln} there are at least $cN^2$ copies of $K_4^-$, with probability $1-o(1)$ and some $c>0$. Let $D$ be the set of the colours of a copy, and suppose that $G_D$ has a component $Z$ with $4$ or $6$ vertices. Then $Z$ is a pattern with $3$ colours and $6$ or $9$ edges. If the copy is contained in $Z$, the excess of the union is $\ex(Z)=1$ or $0$. If not, it is disjoint from $Z$, and the excess of the union is $4+4+3-5-6=0$ or $4+6+3-5-9=-1$. By Lemma~\ref{lem:conf} the mean number of such copies is $O(N)$, so with probability $1-o(1)$ there are at most $N^{3/2}$ of them. By Proposition~\ref{prop:edges}, the graphs $G_D$ of the other copies are connected, with probability $1-o(1)$. So some $G_D$ is connected and contains $K_4^-$. By Theorem~\ref{thm:input} this is also true under $\U$, and Lemma~\ref{lem:tangle} applies.

(c) Let $r=3$ and $\eps_3=\frac{(\delta\rho)^2}6$. By the proof of (a) and by \eqref{eq:alld}, with probability $1-o(1)$ under $\U$, every $D$ for which $G_D$ has no component with $4$ or $6$ vertices satisfies $\lambda_2(G_D)\le3-\eps_3$ and $\lambda_N(G_D)\ge-3+\eps_3$; in particular $G_D$ is then connected. So it suffices to count the sets $D$ for which $G_D$ has such a component. A component with $4$ vertices is a sub-one-factorization of order $4$, and there are $(1+o(1))N/24$ of these by Theorem~\ref{thm:sub}. Two of them with the same three colours would form a pattern of excess $8+3-12=-1$, which does not occur, with probability $1-o(1)$, by Theorem~\ref{thm:patterns}(a). For the components with $6$ vertices and colours at most $\tau_3$, the mean number under $\Qlaw$ is $O(1)$, by the term $h=3$ of \eqref{eq:closedr}. By exchangeability and Theorem~\ref{thm:input}, their number under $\U$ for the colours of three given blocks is at most $\log N$ with probability $1-o(1)$, and there are $\binom K3$ choices of the blocks.\qed

\subsection{Proof of Theorem~\ref{thm:deficit}}
The set $S$ of the $k$ vertices of a copy of $K_k$, properly coloured with $c$ colours, has deficit $\binom k2-c$, and the excess of this pattern is $k+c-\binom k2$. So a set of $k$ vertices has deficit $a$ if and only if it carries a pattern $K_k$ of excess $k-a$. If $a>k$ the excess is negative. There are finitely many such patterns, and by Theorem~\ref{thm:patterns}(a) none of them occurs, with probability $1-o(1)$. By Lemma~\ref{lem:dense}(a) with $m=k$ and $c=\binom{k-1}2$, there is a pattern $K_k$ of deficit $k-1$ in which all the excesses are positive. By Theorem~\ref{thm:patterns}(b) it occurs with probability $1-o(1)$.\qed

\section{Numerical data}\label{sec:numerics}

The programs are in the folder \texttt{program} which accompanies this paper. They are not part of the proofs, and nothing in this section is formally verified.

\subsection{Exact values}
For $N=6$ and $N=8$ all one-factorizations were enumerated: $6$ and $6240$, when the order of the rounds is forgotten. For $N=6$ the union of any two rounds is a Hamiltonian cycle, so $X=0$. For $N=8$ the values of $X$ are
\[
\begin{tabular}{l|rrrrrr}
$X$ & $0$ & $6$ & $14$ & $18$ & $26$ & $42$\\
\hline
number of one-factorizations & $960$ & $1680$ & $2520$ & $420$ & $630$ & $30$
\end{tabular}
\]
with mean $\frac{147}{13}\approx11.31$. For $N=10$ the exact mean is $\frac{26310}{2533}\approx10.387$. It was obtained by counting the one-factorizations which contain two given rounds, for the two possible cycle types; the same count gives the known total $1\,225\,566\,720$. These orders are too small to show the asymptotic behaviour.

\subsection{Simulation}
For larger $N$ we first ran the sequential construction. Each perfect matching was sampled with a Markov chain whose stationary law is exactly uniform. A move breaks an edge of the current matching and lets one of its ends walk randomly along alternating paths until the matching is complete again. We then corrected the bias by a Markov chain on one-factorizations which preserves $\U$: it resamples the way in which the union of three random rounds is divided into three perfect matchings. We have no bound for the mixing time of these chains, and we do not know whether the second one is irreducible. As a check, for $N=8$ we compared the frequencies of the values of $X$ with the exact law in four independent runs of $200000$ samples: the chi-square statistics, with five degrees of freedom, are $11.8$, $2.3$, $6.3$ and $3.9$, so we see no systematic deviation; for $N=10$ the simulated mean is $10.385\pm0.004$.

\begin{table}[ht]
\centering
\begin{tabular}{r r r r r r r r}
\toprule
 & & \multicolumn{3}{c}{four-cycles $X$} & order $4$ & \multicolumn{2}{c}{six-cycles}\\
\cmidrule(lr){3-5}\cmidrule(lr){6-6}\cmidrule(lr){7-8}
$N$ & samples & mean${}-\frac{N(N-1)}8$ & $\frac{\text{variance}}{N^2/8}$ & skewness & $\frac{\text{mean}}{N/24}$ & $\frac{\text{variance}}{N^2/12}$ & correlation\\
\midrule
$6$ & exact & $-3.750$ & $0$ & & $0$ & $0$ & \\
$8$ & exact & $+4.308$ & $7.440$ & $0.49$ & $4.846$ & $0$ & \\
$10$ & exact mean & $-0.863$ & & & & & \\
\midrule
$12$ & $200000$ & $-0.069\pm0.011$ & $1.252$ & $0.51$ & $0.986$ & $1.640$ & $-0.165$\\
$16$ & $150000$ & $-0.131\pm0.015$ & $1.099$ & $0.27$ & $0.989$ & $1.081$ & $+0.011$\\
$24$ & $100000$ & $-0.187\pm0.028$ & $1.057$ & $0.16$ & $0.990$ & $1.007$ & $+0.006$\\
$32$ & $60000$ & $-0.227\pm0.047$ & $1.034$ & $0.10$ & $0.988$ & $1.008$ & $+0.001$\\
$40$ & $40000$ & $+0.048\pm0.072$ & $1.036$ & $0.09$ & $0.998$ & $0.995$ & $-0.001$\\
$60$ & $15000$ & $-0.012\pm0.175$ & $1.020$ & $0.09$ & $1.002$ & $1.004$ & $-0.002$\\
\bottomrule
\end{tabular}
\medskip
\caption{Two-coloured four-cycles, sub-one-factorizations of order $4$ and two-coloured six-cycles. The numbers after $\pm$ are standard errors. The last column is the correlation between the numbers of six-cycles and of four-cycles. By Theorem~\ref{thm:clt} the third column is $o(N)$; the limit law suggests the limits $1$ and $0$ for the fourth and fifth columns.}\label{tab:data}
\end{table}

Table~\ref{tab:data} agrees with Theorem~\ref{thm:clt}, and also suggests that $\Var X\sim N^2/8$. The columns for six-cycles support the expectation stated in Section~\ref{sec:remarks}. For Hamiltonian pairs, the ratio of the variance to the mean of their number is $0.633$, $0.675$ and $0.726$ for $N=32$, $40$ and $60$, while the proportion of the other pairs is $0.626$, $0.667$ and $0.730$. This is close to what one would find if the pairs were uncorrelated. Finally, for $N=60$ one has $\rho_N=4$ in Theorem~\ref{thm:max}, and the largest $X_{ik}$ was $3$ or $4$ in $97\%$ of the samples.

\section{Remarks}\label{sec:remarks}

\subsection{The variance}
We have not proved that $\Var_\U X\sim N^2/8$. What is missing is the uniform integrability of $N^{-2}(X-\E_\U X)^2$ under $\U$, that is, some control of rare one-factorizations with many more four-cycles than usual. A bound for the total variation distance gives no such control. The relative entropy gives more, and this is how the mean was obtained; but the possible contribution of rare clusters of four-cycles to the variance is larger than their contribution to the mean, and the method of Section~\ref{sec:mean} does not seem to suffice with the mere information $\Ent=o(1)$.

\subsection{Cycles of other lengths}
For fixed $l\ge2$ the number of two-coloured cycles of length $2l$ is $(1+o(1))N^2/(4l)$ with high probability, by Theorem~\ref{thm:patterns}. We expect that these numbers, for $l=2,\dots,L$, are asymptotically independent Gaussian variables with variances $N^2/(4l)$. The scheme of this paper reduces this to an analogue of Proposition~\ref{prop:VA} for closed alternating walks of length $2l$, which we have not carried out. We also expect a Gaussian limit for the number of \emph{Hamiltonian pairs}, the pairs of rounds whose union is a single cycle. Here even the mean is not covered by the results above, since Theorem~\ref{thm:input} says nothing on events of probability tending to zero for a single pair. The data of Section~\ref{sec:numerics} support these expectations.

\subsection{Unions of rounds}
The questions of existence in Problem~6 of \cite{DL} and, for small $\eps$, in Problem~7 are not touched by Theorem~\ref{thm:unions}: a one-factorization as in these problems would be exceptional, by part (b). For $r=3$ we do not know whether for every large even $N$ there is a one-factorization in which the union of any three rounds is an expander, with a constant $\eps_3>0$ independent of $N$. By part (c) the obstacles in a typical one-factorization are few, about $N/24$ sub-one-factorizations of order $4$ and a bounded number, in probability, of components with six vertices. One may try to remove them by local changes. We have not done this. For $r\ge4$ it would also be interesting to know the typical value of the maximum of $\lambda_2(G_D)$ over all $D$, up to $o(1)$.

\subsection{Latin squares}\label{ss:latinremark}
We expect that the arguments of Sections~\ref{sec:matchings} to~\ref{sec:limit} can be adapted to one-factorizations of $K_{n,n}$, that is, to Latin squares of order $n$, the rounds being the rows. The input would be the following hypothesis.
\begin{quote}
($*$) For every $\eta<1$, the law of the first $\lfloor\eta n\rfloor$ rows of a uniformly random Latin square of order $n$ is within $o(1)$, in total variation, of the law obtained by choosing each row uniformly among the permutations compatible with the previous rows.
\end{quote}
This is announced, in a stronger form, in \cite[Corollary~5.3]{Mira}, a recent preprint which according to its page is mainly AI-generated and has not been verified by a human. We have read the statement but not checked its proof. What follows is a sketch under this hypothesis, not a theorem. If $(*)$ holds, the method should give $(X-\frac{n(n-1)}4)/n\Longrightarrow\mathcal N(0,\frac14)$ for the number $X$ of intercalates of a uniformly random Latin square of order $n$, in agreement with the expectations recalled in Section~\ref{ss:latin}. The main changes are these.
\begin{itemize}
\item $F_t$ is a bipartite $t$-regular graph, $j=n-t$ and $q=t/n$; the codegrees in \eqref{eq:reg} are those of vertices on the same side. Removing an edge removes one vertex on each side, and in Lemma~\ref{lem:second} the term $k(k-1)$ becomes $\frac12k(k-1)$.
\item There are $\frac12n(n-1)$ pairs $\{e,\opp_i(e)\}$, and $e_F(p)=2$ for all of them, since the two edges of $K_{n,n}$ which join $e$ to $\opp_i(e)$ are in $M_i$. So the term $U_A$ of Proposition~\ref{prop:mean} disappears. One finds that $V_i(t)$ has mean $\frac{t^2}2+O(t+1)$ and
\[
 b_A(t)=\frac{a_t}2+O\Bigl(\frac{a_t(t+1)}{n^2}\Bigr)+o(1),
\]
with conditional variances $\frac{a_t}2+o(n)$ in mean.
\item The block variables have variances $\frac12x_ax_b$ and $\frac14x_a^2$, which add up to $\frac14$, and the centre is $\frac12\binom n2$ up to $o(n)$.
\end{itemize}

\section*{Declaration}

\emph{Use of AI tools.} This work relies heavily on an AI system. Claude (Anthropic; the model Opus~5.6, used through Claude Code) found the statements and the proofs, including their main ideas, wrote the text, wrote and ran the programs of Section~\ref{sec:numerics}, and carried out the formal verification of the input described in Section~\ref{ss:input}. The proofs have been reread critically by separate AI agents. These rereadings are not a substitute for peer review: no human expert has checked the paper. The author directed the work.

\bibliographystyle{alphaurl}
\bibliography{references}

\end{document}